\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo,microtype}
\usepackage[margin=27mm,top=27mm,bottom=28mm,headsep=7mm]{geometry}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{linkink}{HTML}{174965}
\definecolor{curveink}{HTML}{135880}
\definecolor{peakink}{HTML}{B0401A}
\hypersetup{colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink,
  pdftitle={Convex cones maximizing the mean absolute deviation of conic intrinsic volumes},
  pdfsubject={Sections 1, 2, 3, 4, 5 and 6}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\MAD}{MAD}
\DeclareMathOperator{\Circ}{Circ}
\newcommand{\law}{\mathrel{\stackrel{\mathrm d}{=}}}
\newcommand{\K}{K_{\alpha}}
\newcommand{\MadFive}{%
  \draw[profile]
  (0,0.5)
  .. controls (0.0278979,0.5328665) and (0.0557958,0.5613471) .. (0.0836937,0.5820793)
  .. controls (0.0976427,0.5924454) and (0.1115916,0.6008868) .. (0.1255406,0.6071052)
  .. controls (0.1394896,0.6133236) and (0.1534385,0.6173172) .. (0.1673875,0.6189103)
  .. controls (0.1838456,0.6743211) and (0.2003037,0.7256539) .. (0.2167618,0.7710069)
  .. controls (0.2332200,0.8163600) and (0.2496781,0.8557198) .. (0.2661362,0.8876713)
  .. controls (0.2825943,0.9196228) and (0.2990524,0.9441567) .. (0.3155106,0.9605159)
  .. controls (0.3319687,0.9768751) and (0.3484268,0.9850561) .. (0.3648849,0.9850561)
  .. controls (0.3762511,0.9850561) and (0.3876172,0.9811708) .. (0.3989834,0.9736119)
  .. controls (0.4158195,1.0095733) and (0.4326556,1.0378719) .. (0.4494917,1.0569275)
  .. controls (0.4663278,1.0759832) and (0.4831639,1.0857864) .. (0.5000000,1.0857864);
}
\newcommand{\MadSix}{%
  \draw[profile]
  (0,0.5)
  .. controls (0.0243637,0.5324849) and (0.0487274,0.5610414) .. (0.0730911,0.5825076)
  .. controls (0.0852730,0.5932406) and (0.0974548,0.6022113) .. (0.1096367,0.6091281)
  .. controls (0.1218185,0.6160450) and (0.1340004,0.6209064) .. (0.1461823,0.6235280)
  .. controls (0.1615317,0.6846579) and (0.1768812,0.7416422) .. (0.1922307,0.7921460)
  .. controls (0.2075802,0.8426498) and (0.2229297,0.8866544) .. (0.2382792,0.9224145)
  .. controls (0.2536287,0.9581745) and (0.2689782,0.9856773) .. (0.2843277,1.0040039)
  .. controls (0.2996771,1.0223305) and (0.3150266,1.0314768) .. (0.3303761,1.0314768)
  .. controls (0.3339518,1.0314768) and (0.3375274,1.0309846) .. (0.3411030,1.0300083)
  .. controls (0.3498569,1.0562630) and (0.3586107,1.0799036) .. (0.3673646,1.1004834)
  .. controls (0.3761184,1.1210632) and (0.3848723,1.1385809) .. (0.3936261,1.1527135)
  .. controls (0.4023800,1.1668462) and (0.4111338,1.1775931) .. (0.4198876,1.1847702)
  .. controls (0.4286415,1.1919473) and (0.4373953,1.1955544) .. (0.4461492,1.1955544)
  .. controls (0.4551243,1.1955544) and (0.4640995,1.1917622) .. (0.4730746,1.1842989)
  .. controls (0.4820497,1.1768356) and (0.4910249,1.1657020) .. (0.5000000,1.1511736);
}
\newcommand{\MadPanel}[3]{%
  \begin{tikzpicture}[x=0.402\linewidth,y=0.348\linewidth,
      every node/.style={font=\small,inner sep=1.5pt},
      profile/.style={draw=curveink,line width=1.15pt,line join=round,line cap=round}]
    \node[anchor=south] at (.5,1.26) {$d=#1$};
    \foreach \y in {0.5,0.7,0.9,1.1} {
      \draw[black!14,line width=.35pt] (0,\y) -- (1,\y);
      \node[left] at (-.01,\y) {$\y$};
    }
    \draw[black!50,densely dashed,line width=.45pt] (.5,.437) -- (.5,1.235);
    \draw[black!75,line width=.45pt] (0,1.235) -- (0,.437) -- (1,.437);
    \foreach \x/\lab in {0/0,.25/{\pi/8},.5/{\pi/4},.75/{3\pi/8},1/{\pi/2}} {
      \draw[black!75,line width=.45pt] (\x,.437) -- (\x,.412);
      \node[below] at (\x,.402) {$\lab$};
    }
    #2
    \begin{scope}[xshift=0.402\linewidth,xscale=-1]
      #2
    \end{scope}
    \foreach \p in {#3}
      \filldraw[fill=peakink,draw=white,line width=.45pt] \p circle[radius=2.25pt];
  \end{tikzpicture}%
}

\definecolor{outsideink}{HTML}{A34929}
\definecolor{insideink}{HTML}{087467}
\newcommand{\OuterPair}{%
  \draw[functioncurve,outsideink]
    (0,0.25)
    .. controls (0,0.2677944) and (0.0068002,0.2830087) .. (0.0201284,0.2935358)
    .. controls (0.0334566,0.3040629) and (0.0533098,0.3098518) .. (0.078893,0.3098518)
    .. controls (0.1077841,0.3098518) and (0.1439873,0.3023999) .. (0.1856599,0.2884214)
    .. controls (0.2273325,0.2744428) and (0.2744598,0.2540027) .. (0.3246431,0.2303265)
    .. controls (0.3748263,0.2066503) and (0.4280477,0.1798657) .. (0.4815983,0.1539924)
    .. controls (0.5351489,0.1281191) and (0.5890098,0.1032723) .. (0.6404395,0.0823653)
    .. controls (0.6918692,0.0614582) and (0.7408495,0.0445258) .. (0.7848873,0.0322051)
    .. controls (0.8289251,0.0198844) and (0.8680048,0.0121133) .. (0.9001373,0.007473)
    .. controls (0.9322699,0.0028327) and (0.9574438,0.0012061) .. (0.9743778,0.0005239)
    .. controls (0.98291853,0.000179792) and (0.99145927,0) .. (1,0);
}
\newcommand{\InnerPair}{%
  \draw[functioncurve,insideink]
    (0,-0)
    .. controls (0,0.0537337) and (0.0068905,0.1127519) .. (0.0203919,0.170726)
    .. controls (0.0338933,0.2287001) and (0.0540026,0.2854738) .. (0.0799042,0.334205)
    .. controls (0.1058058,0.3829361) and (0.1374937,0.4234639) .. (0.1736827,0.4508841)
    .. controls (0.2098717,0.4783042) and (0.2505535,0.492528) .. (0.2940781,0.492528)
    .. controls (0.3319573,0.492528) and (0.3719799,0.4818375) .. (0.4129127,0.4624685)
    .. controls (0.4538455,0.4430995) and (0.4956832,0.4151175) .. (0.5371366,0.3824145)
    .. controls (0.57859,0.3497115) and (0.6196537,0.3123808) .. (0.6590624,0.2749756)
    .. controls (0.698471,0.2375703) and (0.7362196,0.200179) .. (0.7711448,0.1666217)
    .. controls (0.8060701,0.1330645) and (0.8381675,0.1033952) .. (0.866448,0.0796102)
    .. controls (0.8947285,0.0558252) and (0.9191885,0.0379279) .. (0.9390743,0.0256538)
    .. controls (0.95896,0.0133797) and (0.9742689,0.0066851) .. (0.9845292,0.0033582)
    .. controls (0.9947896,0.0000314) and (1,0) .. (1,0);
}
\newcommand{\MiddleFunction}{%
  \draw[functioncurve,curveink]
    (0,-0)
    .. controls (0,-0) and (0.003223,0.0061099) .. (0.0096074,0.0184131)
    .. controls (0.0159917,0.0307163) and (0.0255369,0.0492144) .. (0.0380602,0.0729192)
    .. controls (0.0505835,0.0966241) and (0.0660842,0.1255228) .. (0.0842652,0.1576402)
    .. controls (0.1024462,0.1897575) and (0.1233066,0.2250676) .. (0.1464466,0.2609015)
    .. controls (0.1927266,0.3325693) and (0.2481905,0.405929) .. (0.3086583,0.4587405)
    .. controls (0.3388922,0.4851462) and (0.3703587,0.5064695) .. (0.4024548,0.5209105)
    .. controls (0.434551,0.5353514) and (0.4672751,0.5428932) .. (0.5,0.5428932)
    .. controls (0.5327249,0.5428932) and (0.565449,0.5353514) .. (0.5975452,0.5209105)
    .. controls (0.6296413,0.5064695) and (0.6611078,0.4851462) .. (0.6913417,0.4587405)
    .. controls (0.7518095,0.405929) and (0.8072734,0.3325693) .. (0.8535534,0.2609015)
    .. controls (0.8766934,0.2250676) and (0.8975538,0.1897575) .. (0.9157348,0.1576402)
    .. controls (0.9339158,0.1255228) and (0.9494165,0.0966241) .. (0.9619398,0.0729192)
    .. controls (0.9744631,0.0492144) and (0.9840083,0.0307163) .. (0.9903926,0.0184131)
    .. controls (0.996777,0.0061099) and (1,0) .. (1,0);
}
\newcommand{\FiveFunctions}{%
  \begin{tikzpicture}[x=.79\linewidth,y=.47\linewidth,
      every node/.style={font=\small,inner sep=1.5pt},
      functioncurve/.style={line width=1.03pt,line cap=round,line join=round}]
    \foreach \y in {.1,.2,.3,.4,.5}{
      \draw[black!14,line width=.35pt] (0,\y)--(1,\y);
      \node[left] at (-.01,\y) {$0\y$};
    }
    \foreach \x in {.2,.4,.6,.8}
       \draw[black!50,densely dashed,line width=.45pt] (\x,0)--(\x,.618);
    \draw[black!80,line width=.4pt] (0,.618)--(0,0)--(1,0);
    \foreach \x/\lab in {0/0,.2/{1/5},.4/{2/5},.6/{3/5},.8/{4/5},1/1}{
      \draw[black!80,line width=.45pt] (\x,0)--(\x,-.018);
      \node[below] at (\x,-.026) {$\lab$};
    }
    \node[right] at (1.02,0) {$u$};
    \OuterPair
    \InnerPair
    \begin{scope}[xshift=.79\linewidth,xscale=-1]
      \OuterPair
      \InnerPair
    \end{scope}
    \MiddleFunction
    \filldraw[fill=outsideink,draw=white,line width=.45pt] (0.078893,0.3098518) circle[radius=2.2pt];
    \node[above=2pt,text=outsideink] at (0.044,0.3098518) {$F_0$};
    \filldraw[fill=insideink,draw=white,line width=.45pt] (0.2940781,0.492528) circle[radius=2.2pt];
    \node[above=2pt,text=insideink] at (0.2940781,0.492528) {$F_1$};
    \filldraw[fill=curveink,draw=white,line width=.45pt] (0.5,0.5428932) circle[radius=2.2pt];
    \node[above=2pt,text=curveink] at (0.5,0.5428932) {$F_2$};
    \filldraw[fill=insideink,draw=white,line width=.45pt] (0.7059219,0.492528) circle[radius=2.2pt];
    \node[above=2pt,text=insideink] at (0.7059219,0.492528) {$F_3$};
    \filldraw[fill=outsideink,draw=white,line width=.45pt] (0.921107,0.3098518) circle[radius=2.2pt];
    \node[above=2pt,text=outsideink] at (0.956,0.3098518) {$F_4$};
  \end{tikzpicture}%
}

\definecolor{sumink}{HTML}{087467}
\newcommand{\ReflectedFunctions}{%
  \begin{tikzpicture}[x=.68\linewidth,y=.285\linewidth,
      every node/.style={font=\small,inner sep=1.4pt},
      profilefour/.style={line width=1.04pt,line cap=round,line join=round}]
    \foreach \y/\tick in {0/61,.166667/62,.333333/63,.5/64,.666667/65,.833333/66,1/67}{
      \draw[black!14,line width=.35pt] (0,\y)--(1,\y);
      \node[left] at (-.014,\y) {$0.\tick$};
    }
    \draw[black!35,densely dashed,line width=.45pt] (.5,0)--(.5,1);
    \draw[black!65,line width=.45pt] (1,1)--(0,1)--(0,0)--(1,0);
    \foreach \x/\low/\high in {0/{2/7}/{4/7},.5/{5/14}/{1/2},1/{3/7}/{3/7}}{
      \draw[black!70,line width=.45pt] (\x,0)--(\x,-.025);
      \draw[black!70,line width=.45pt] (\x,1)--(\x,1.025);
      \node[below] at (\x,-.035) {$\low$};
      \node[above] at (\x,1.035) {$\high$};
    }
    \node[right] at (1.066,-.085) {$u$};
    \node[right] at (1.066,1.085) {$u_*$};
    \draw[profilefour,peakink] (0,0.0361137)
      .. controls (0.0416667,0.102106) and (0.0833333,0.1592581) .. (0.125,0.2078209)
      .. controls (0.1666667,0.2563838) and (0.2083333,0.2963574) .. (0.25,0.3280155)
      .. controls (0.2916667,0.3596736) and (0.3333333,0.3830164) .. (0.375,0.3983384)
      .. controls (0.4166667,0.4136604) and (0.4583333,0.4209618) .. (0.5,0.4205564)
      .. controls (0.5416667,0.4201509) and (0.5833333,0.4120387) .. (0.625,0.3965512)
      .. controls (0.6666667,0.3810636) and (0.7083333,0.3582008) .. (0.75,0.3283105)
      .. controls (0.7916667,0.2984201) and (0.8333333,0.2615022) .. (0.875,0.2179195)
      .. controls (0.9166667,0.1743368) and (0.9583333,0.1240893) .. (1,0.0675535);
    \draw[profilefour,sumink,dash pattern=on 3.2pt off 2pt] (0,0.5178848)
      .. controls (0.0416667,0.578147) and (0.0833333,0.6310752) .. (0.125,0.6765366)
      .. controls (0.1666667,0.721998) and (0.2083333,0.7599926) .. (0.25,0.790426)
      .. controls (0.2916667,0.8208593) and (0.3333333,0.8437315) .. (0.375,0.8589858)
      .. controls (0.4166667,0.8742402) and (0.4583333,0.8818768) .. (0.5,0.8818768)
      .. controls (0.5416667,0.8818768) and (0.5833333,0.8742402) .. (0.625,0.8589858)
      .. controls (0.6666667,0.8437315) and (0.7083333,0.8208593) .. (0.75,0.790426)
      .. controls (0.7916667,0.7599926) and (0.8333333,0.721998) .. (0.875,0.6765366)
      .. controls (0.9166667,0.6310752) and (0.9583333,0.578147) .. (1,0.5178848);
    \draw[profilefour,curveink] (0,0.5947401)
      .. controls (0.0416667,0.654242) and (0.0833333,0.7064947) .. (0.125,0.7513722)
      .. controls (0.1666667,0.7962497) and (0.2083333,0.8337521) .. (0.25,0.8637898)
      .. controls (0.2916667,0.8938274) and (0.3333333,0.9164004) .. (0.375,0.9314549)
      .. controls (0.4166667,0.9465095) and (0.4583333,0.9540457) .. (0.5,0.9540457)
      .. controls (0.5416667,0.9540457) and (0.5833333,0.9465095) .. (0.625,0.9314549)
      .. controls (0.6666667,0.9164004) and (0.7083333,0.8938274) .. (0.75,0.8637898)
      .. controls (0.7916667,0.8337521) and (0.8333333,0.7962497) .. (0.875,0.7513722)
      .. controls (0.9166667,0.7064947) and (0.9583333,0.654242) .. (1,0.5947401);
    \draw[peakink,line width=.48pt] (1.007,0.0675535)--(1.057,0.135)--(1.09,0.135);
    \node[right,text=peakink] at (1.095,0.135) {$F_2(\alpha)$};
    \draw[sumink,line width=.48pt] (1.007,0.5178848)--(1.057,0.46)--(1.09,0.46);
    \node[right,text=sumink] at (1.095,0.46) {$S_3(u_*)$};
    \draw[curveink,line width=.48pt] (1.007,0.5947401)--(1.057,0.69)--(1.09,0.69);
    \node[right,text=curveink] at (1.095,0.69) {$F_3(\alpha_*)$};
  \end{tikzpicture}%
}

\begin{document}

\title[Mean absolute deviation of conic intrinsic volumes]{%
  Convex cones maximizing the\\mean absolute deviation of conic intrinsic volumes}

\author{Zakhar Kabluchko}
\address{
Zakhar Kabluchko:
Institut f\"ur Mathematische Stochastik,
Universit\"at M\"unster,
Orl\'eans-Ring 10,
48149 M\"unster, Germany}
\email{zakhar.kabluchko@uni-muenster.de}

\date{\today}

\begin{abstract}
To every nonempty closed convex cone $C\subseteq\mathbb R^d$
one can associate its conic intrinsic volumes
$\upsilon_0(C),\ldots,\upsilon_d(C)$.
These are nonnegative numbers whose sum is one.
They therefore define the distribution of an integer-valued
random variable $V_C$ by
\[
  \mathbb P\{V_C=k\}=\upsilon_k(C),
  \qquad k=0,\ldots,d.
\]
For each fixed ambient dimension $d\ge 2$, we determine all
nonempty closed convex cones $C\subseteq\mathbb R^d$ that
maximize the mean absolute deviation
\[
  \mathbb E\bigl|V_C-\mathbb E V_C\bigr|.
\]

We prove that every maximizing cone is circular and that
the answer depends on the parity of $d$.
Recall that a circular cone of half-opening angle $\alpha$
consists of the origin and all nonzero vectors making an
angle of at most $\alpha$ with a fixed unit vector.

If $d$ is odd, the unique maximizing cone, up to orthogonal
transformations, is the Lorentz cone, that is, the circular
cone of half-opening angle $\pi/4$.
If $d$ is even, there are exactly two maximizing cones
up to orthogonal transformations. They are the circular
cones of half-opening angles $\alpha_d$ and
$\pi/2-\alpha_d$ for a unique $\alpha_d\in(0,\pi/4)$.
In particular, the two maximizing cones are polar to one
another up to an orthogonal transformation.

We further prove that, as $d\to\infty$ through the even
integers,
\[
  \alpha_d=\frac{\pi}{4}-\frac{1}{2d}
            +\frac{5}{12d^3}+O(d^{-4}).
\]
Thus both maximizing half-opening angles converge to $\pi/4$.
Interestingly, the difference between the statistical
dimensions $\mathbb E V_C$ of the two maximizing cones
converges to one.
\end{abstract}

\medskip


\maketitle
\markboth{Mean absolute deviation of conic intrinsic volumes}
         {Mean absolute deviation of conic intrinsic volumes}

\medskip
\noindent\textbf{Use of artificial intelligence.}
ChatGPT (GPT-6.3 Astra, OpenAI)  developed the mathematical ideas and proofs
of the new results presented in this paper and wrote the
manuscript. Zakhar Kabluchko directed the research through
a series of questions and suggestions and guided the
organization and exposition of the paper. ChatGPT also
conducted two rounds of mathematical verification.
The human has not personally checked the proofs.
\medskip

\section{Introduction and main results}\label{sec:introduction}

\subsection{Conic intrinsic volumes and the mean absolute deviation}
\label{subsec:mad-question}

Let $C$ be a nonempty closed convex cone in $\R^d$. Its \emph{conic
intrinsic volumes} $\upsilon_0(C),\ldots,\upsilon_d(C)$ are nonnegative
numbers with sum one. They determine the distribution of an integer-valued
random variable $V_C$ by
\begin{equation}\label{eq:intrinsic-law}
  \PP\{V_C=k\}=\upsilon_k(C),\qquad k=0,\ldots,d.
\end{equation}
For a polyhedral cone, $V_C$ has a simple geometric interpretation.
Let $g$ be a standard Gaussian vector in $\R^d$ and let $\Pi_C(g)$ be
the point of $C$ nearest to $g$. There is a unique face of $C$ whose
relative interior contains $\Pi_C(g)$. The dimension of this random
face has the distribution~\eqref{eq:intrinsic-law}.

For a general closed
convex cone, one defines the intrinsic volumes by approximation with
polyhedral cones. More precisely, if $C_n$ are polyhedral cones and
$C_n\cap\mathbb B^d$ converges to $C\cap\mathbb B^d$ in the Hausdorff
metric, where $\mathbb B^d$ is the closed Euclidean unit ball, then
$\upsilon_k(C)=\lim_{n\to\infty}\upsilon_k(C_n)$ for each $k$.
The limits are independent of the approximating sequence. See
\cite[Definitions~5.1 and~5.4]{ALMT} and
\cite[Proposition~8.2]{McCoyTropp}. These references use spherical
sections. For nonzero cones, convergence of the spherical sections
implies convergence of the ball sections by radial scaling. Conversely,
if $\|x\|=1$ and $\|x-y\|\le\varepsilon<1$, then $y\ne0$.
Normalizing $y$ moves it by at most $\varepsilon$, so the resulting
unit vector is within $2\varepsilon$ of $x$.
The cone $\{0\}$ is isolated in both metrics.

The expectation of $V_C$ is called the \emph{statistical dimension} of $C$.
It is given by
\begin{equation}\label{eq:statistical-dimension}
  \delta(C):=\E V_C=\sum_{k=0}^d k\,\upsilon_k(C).
\end{equation}
If $C$ is a linear subspace, its only nonempty face is $C$ itself.
Hence $V_C=\dim C$ almost surely and $\delta(C)=\dim C$. For more
general cones the statistical dimension can be nonintegral. It plays
a role analogous to that of dimension in questions about intersections
with random subspaces. For example, let $L$ be a uniformly distributed
random subspace of codimension $m$ in $\R^d$. The probability that
$C\cap L\ne\{0\}$ is close to one when $m$ is sufficiently far below
$\delta(C)$ and close to zero when $m$ is sufficiently far above it.
See \cite[Theorems~I and~7.1]{ALMT} for quantitative bounds and
\cite[Theorem~II]{ALMT} for an application to convex optimization.

\medskip
For the main properties of conic intrinsic volumes and their
applications, we refer the reader to the monograph of
Schneider~\cite{Schneider} and the papers of Amelunxen and
Lotz~\cite{AmelunxenLotz}, Amelunxen, Lotz, McCoy and
Tropp~\cite{ALMT}, and McCoy and Tropp~\cite{McCoyTropp}.

\medskip
How far can the random variable $V_C$ fluctuate about its expectation?
We measure the size of its fluctuations by the \emph{mean absolute
deviation}
\begin{equation}\label{eq:mad}
  \MAD(C):=\E\bigl|V_C-\delta(C)\bigr|
     =\sum_{k=0}^d |k-\delta(C)|\,\upsilon_k(C).
\end{equation}

The main question studied in the present paper is the following.
\medskip
\begin{quote}
  \setlength{\fboxsep}{8pt}
  \setlength{\fboxrule}{0.5pt}
  \noindent\fbox{%
    \parbox{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}{%
      \centering
      \itshape
      For a fixed ambient dimension $d$, which nonempty
      closed convex cones $C\subseteq\R^d$ maximize $\MAD(C)$?%
    }%
  }
\end{quote}
\medskip

A related question concerns the variance
$\Var(V_C)=\E[(V_C-\delta(C))^2]$. In his 2015 Oberwolfach report,
Lotz~\cite[p.~2222]{Lotz} asked whether, among cones in $\R^d$ with a
\emph{prescribed statistical dimension}, a circular cone has the largest
variance. Amelunxen~\cite[Section \emph{Variance conjecture}]{Amelunxen18}
subsequently conjectured an affirmative answer. To explain the connection
with our question, we first describe the family of circular cones and
recall what is known when the statistical dimension is prescribed.

\subsection{Circular cones and previously established extremal properties}
\label{subsec:circular-cones}

Suppose that $d\ge2$ and let $e_1$ be the first standard basis vector
of $\R^d$. For $0\le\alpha\le\pi/2$ put
\begin{equation}\label{eq:circular-cone}
  \K:=\Circ_d(\alpha)
     :=\{x\in\R^d:\langle x,e_1\rangle\ge\|x\|\cos\alpha\}.
\end{equation}
Thus a nonzero vector belongs to $\K$ precisely when it makes an
angle of at most $\alpha$ with $e_1$. We call $\K$ and all its
orthogonal images \emph{circular cones of half-opening angle $\alpha$}.
In particular, $K_0$ is a ray, $K_{\pi/2}$ is a halfspace, and
\begin{equation}\label{eq:lorentz-cone}
  \Lambda_d:=K_{\pi/4}
   =\{x\in\R^d:x_1\ge\sqrt{x_2^2+\cdots+x_d^2}\}
\end{equation}
is the \emph{Lorentz cone}.

The polar cone of $C$ is
$C^\circ=\{y\in\R^d:\langle x,y\rangle\le0\text{ for all }x\in C\}$.
Polarity reverses the order of the intrinsic volumes,
$\upsilon_k(C^\circ)=\upsilon_{d-k}(C)$, by \cite[Fact~5.5, (5.2)]{ALMT}.
Equivalently, $V_{C^\circ}\law d-V_C$, where $\law$ denotes equality
in distribution. In particular,
\begin{equation}\label{eq:polar-moments}
  \delta(C^\circ)=d-\delta(C),\qquad \MAD(C^\circ)=\MAD(C).
\end{equation}
For circular cones the polar has the opposite axis and the complementary
half-opening angle,
\begin{equation}\label{eq:polar-circular}
  K_\alpha^\circ=-K_{\pi/2-\alpha}.
\end{equation}
Since the intrinsic volumes are invariant under orthogonal transformations,
\eqref{eq:polar-moments} and \eqref{eq:polar-circular} yield
$\delta(\Lambda_d)=d/2$.

\medskip
\noindent\textit{Intrinsic volumes of a circular cone.}
Write $q_k(\alpha)=\upsilon_k(\K)$. For $1\le k\le d-1$ we have
\begin{equation}\label{eq:interior-volumes}
  q_k(\alpha)=
  \frac{\Gamma(d/2)}
       {2\Gamma((k+1)/2)\Gamma((d-k+1)/2)}
       \sin^{k-1}\alpha\,\cos^{d-k-1}\alpha,
\end{equation}
with the convention $0^0=1$ at the endpoints. See
\cite[Example~4.4.8]{Amelunxen11} and \cite[Appendix~D, (D.2)]{ALMT}.
The last intrinsic volume is the fraction of the surface area of the
unit sphere occupied by the spherical cap $\K\cap\mathbb S^{d-1}$.
Integrating in the angle from $e_1$ gives
\begin{equation}\label{eq:top-volume}
  q_d(\alpha)=
  \frac{\Gamma(d/2)}{\sqrt{\pi}\,\Gamma((d-1)/2)}
    \int_0^\alpha\sin^{d-2}\beta\dd\beta .
\end{equation}
By \eqref{eq:polar-circular}, the zeroth intrinsic volume is
\begin{equation}\label{eq:bottom-volume}
  q_0(\alpha)=q_d(\pi/2-\alpha)=
  \frac{\Gamma(d/2)}{\sqrt{\pi}\,\Gamma((d-1)/2)}
    \int_0^{\pi/2-\alpha}\sin^{d-2}\beta\dd\beta .
\end{equation}

\medskip
\noindent\textit{Prescribing the statistical dimension.}
For a circular cone we write
\begin{equation}\label{eq:angular-mean}
  \mu(\alpha):=\delta(\K)=\sum_{k=0}^d kq_k(\alpha).
\end{equation}
The function $\mu$ is continuous by
\eqref{eq:interior-volumes}--\eqref{eq:bottom-volume}. It is also
strictly increasing. Indeed, if $0\le\alpha<\beta\le\pi/2$, then
$\K\subsetneq K_\beta$, and statistical dimension is strictly increasing
under strict inclusion of closed convex cones
\cite[Remark~1.9]{Kabluchko}. At $\alpha=0$ the two masses $q_0(0)$ and
$q_1(0)$ are both $1/2$, and the other masses vanish. This gives
$\mu(0)=1/2$, and polarity gives $\mu(\pi/2)=d-1/2$. Thus $\mu$
maps $[0,\pi/2]$ bijectively onto $[1/2,d-1/2]$.

Every nonempty closed convex cone $C$ other than $\{0\}$ and $\R^d$
contains a ray and is contained in a halfspace through the origin.
Consequently $1/2\le\delta(C)\le d-1/2$. For each $\delta$ in this
interval there is a unique $\alpha$ with $\mu(\alpha)=\delta$.
We write $C_d(\delta)$ for the cone $\K$ with this angle.

\medskip
\noindent\textit{Maximization at fixed statistical dimension.}
Suppose $\delta(C)=\delta\in[1/2,d-1/2]$. By
\cite[Theorem~1.3]{Kabluchko}, $V_C$ is dominated by $V_{C_d(\delta)}$
in \emph{convex order}. This means that for every convex function
$\varphi:\R\to\R$,
\begin{equation}\label{eq:convex-order}
  \E\varphi(V_C)\le\E\varphi(V_{C_d(\delta)}).
\end{equation}
If the restriction of $\varphi$ to $\{0,\ldots,d\}$ is not affine,
equality in \eqref{eq:convex-order} holds precisely when $C$ is an
orthogonal image of $C_d(\delta)$.

The fact that the two means agree is essential here. We can subtract
the same number $\delta$ from both random variables before comparing
their deviations. Applying \eqref{eq:convex-order} first with
$\varphi(x)=(x-\delta)^2$ and then with $\varphi(x)=|x-\delta|$ gives
\begin{align}
  \Var(V_C)&\le\Var(V_{C_d(\delta)}), \label{eq:fixed-var}\\
  \MAD(C)&\le\MAD(C_d(\delta)). \label{eq:fixed-mad}
\end{align}
In each case equality holds precisely for circular cones.
For \eqref{eq:fixed-mad} it matters that strict convexity is unnecessary.
Indeed, for $0<\delta<d$ the graph of $x\mapsto|x-\delta|$ lies strictly
below the line segment joining $(0,\delta)$ and $(d,d-\delta)$ at
each of the integers $1,\ldots,d-1$. See also \cite[Corollary~1.4 and (1.24)]{Kabluchko}.

\medskip
\noindent\textit{Allowing the statistical dimension to vary.}
Inequality~\eqref{eq:fixed-var} answers the question of Lotz and proves
the conjecture of Amelunxen. For the variance one also knows which
statistical dimension to choose. By \cite[Corollary~1.7]{Kabluchko},
\begin{equation}\label{eq:unrestricted-var}
  \Var(V_C)\le\Var(V_{\Lambda_d})
\end{equation}
for every nonempty closed convex cone $C\subseteq\R^d$, with equality
precisely for orthogonal images of $\Lambda_d$.

For the mean absolute deviation, \eqref{eq:fixed-mad} reduces our
question to maximizing the continuous function
\begin{equation}\label{eq:angular-mad}
  M_d(\alpha):=\MAD(\K)
   =\sum_{k=0}^d |k-\mu(\alpha)|\,q_k(\alpha),
   \qquad 0\le\alpha\le\pi/2 .
\end{equation}
Indeed, the cones $\{0\}$ and $\R^d$ cannot maximize $\MAD(C)$,
since their mean absolute deviation is zero and that of a ray is $1/2$.
For all remaining cones the comparison in \eqref{eq:fixed-mad} applies,
and it is strict for every noncircular cone. Thus every maximizer is circular, and it remains to
determine its half-opening angle. The Lorentz cone in
\eqref{eq:unrestricted-var} corresponds to $\alpha=\pi/4$. Does this
angle also maximize $M_d$?

\subsection{Main result: Convex cones maximizing the mean absolute deviation}
\label{subsec:maximizers}

The characterization of the nonempty closed convex cones
$C\subseteq\R^d$ that maximize $\MAD(C)$ depends on the parity of $d$.

\medskip
\begingroup
\setlength{\fboxsep}{8pt}
\setlength{\fboxrule}{0.5pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{theorem}\label{thm:mad-maximizers}
Let $d\ge2$ and let $O(d)$ denote the orthogonal group of $\R^d$.
\begin{enumerate}
\item[\textup{(a)}] If $d$ is odd, then every nonempty closed
convex cone $C\subseteq\R^d$ satisfies
\begin{equation}\label{eq:odd-maximum}
  \MAD(C)\le \MAD(\Lambda_d).
\end{equation}
Equality holds if and only if $C=Q\Lambda_d$ for some $Q\in O(d)$.

\item[\textup{(b)}] If $d$ is even, there is a unique angle
$\alpha_d\in(0,\pi/4)$ such that
\begin{equation}\label{eq:even-maximum}
  \MAD(C)\le M_d(\alpha_d)=M_d(\pi/2-\alpha_d)
\end{equation}
for every nonempty closed convex cone $C\subseteq\R^d$.
The maximum is attained if and only if $C=QK_{\alpha_d}$
or $C=QK_{\pi/2-\alpha_d}$ for some $Q\in O(d)$.
\end{enumerate}
\end{theorem}
\end{minipage}%
}\par
\endgroup
\medskip

Thus, up to orthogonal transformations, there is one maximizing cone
in odd dimensions and there are two in even dimensions. In the latter
case, the two cones are polar to one another up to an orthogonal
transformation by \eqref{eq:polar-circular}. They have different
statistical dimensions, one smaller and the other larger than $d/2$,
since $\mu$ is strictly increasing and $\mu(\pi/4)=d/2$.

In dimension one the only nonempty closed convex cones are $\{0\}$,
$\R$ and the two rays. For a ray, $V_C$ takes the values $0$ and $1$
with probability $1/2$ each. Thus the two rays maximize $\MAD(C)$,
and the maximum is $1/2$.

\begin{example}[The plane]\label{ex:plane}
For $d=2$, formulas \eqref{eq:interior-volumes}--\eqref{eq:bottom-volume}
give
\begin{equation}\label{eq:plane-law}
  \bigl(q_0(\alpha),q_1(\alpha),q_2(\alpha)\bigr)
   =\left(\frac12-\frac{\alpha}{\pi},\frac12,\frac{\alpha}{\pi}\right),
   \qquad \mu(\alpha)=\frac12+\frac{2\alpha}{\pi}.
\end{equation}
Suppose first that $0\le\alpha\le\pi/4$. Then
$1/2\le\mu(\alpha)\le1$, so $0$ is the only possible value of
$V_{\K}$ strictly below its mean. Write $\mu=\mu(\alpha)$. The value
$0$ contributes $\mu q_0(\alpha)$ to the mean absolute deviation.
Since $\E(V_{\K}-\mu)=0$, the values above the mean contribute
exactly the same amount. Hence
\begin{equation}\label{eq:plane-mad}
  M_2(\alpha)=2\mu q_0(\alpha)
     =\mu\left(\frac32-\mu\right)
     =\frac9{16}-\left(\mu-\frac34\right)^2.
\end{equation}
The maximum on this interval is attained only at $\mu=3/4$, that is,
at $\alpha_2=\pi/8$. By \eqref{eq:polar-moments} and
\eqref{eq:polar-circular}, the unique maximizing angle on
$[\pi/4,\pi/2]$ is $3\pi/8$. The maximum is $9/16$, whereas the
Lorentz cone has mean absolute deviation $1/2$.
\end{example}

\begin{example}[Three dimensions]\label{ex:three}
For $d=3$, substituting $\alpha=\pi/4$ into
\eqref{eq:interior-volumes}--\eqref{eq:bottom-volume} gives
\begin{equation}\label{eq:three-law}
  \bigl(\upsilon_0(\Lambda_3),\ldots,\upsilon_3(\Lambda_3)\bigr)
     =\frac14\bigl(2-\sqrt2,\sqrt2,\sqrt2,2-\sqrt2\bigr).
\end{equation}
The distances of $0$ and $3$ from the mean $3/2$ are both $3/2$,
and those of $1$ and $2$ are both $1/2$. Consequently, by
Theorem~\ref{thm:mad-maximizers}\textup{(a)}, the largest possible
mean absolute deviation in $\R^3$ is
\begin{equation}\label{eq:three-mad}
  \MAD(\Lambda_3)=3\upsilon_0(\Lambda_3)+\upsilon_1(\Lambda_3)
               =\frac{3-\sqrt2}{2}.
\end{equation}
\end{example}

\subsection{Why does the parity of the dimension matter?}
\label{subsec:parity}

Consider what happens to $M_d(\alpha)$ when $\alpha$ passes through
$a:=\pi/4$. By polarity,
\begin{equation}\label{eq:reflection}
  q_i(\pi/2-\alpha)=q_{d-i}(\alpha),\quad
  \mu(\pi/2-\alpha)=d-\mu(\alpha),\quad
  M_d(\pi/2-\alpha)=M_d(\alpha).
\end{equation}
In particular, $M_d$ is symmetric about $a$. The crucial point is that
the mean $\mu(a)=d/2$ is a possible value of $V_{\Lambda_d}$ exactly
when $d$ is even. In that case the term with index $d/2$ in
\eqref{eq:angular-mad} vanishes at $a$ and grows linearly to first
order on either side of $a$.

\begin{proposition}\label{prop:local}
If $d\ge3$ is odd, then $M_d$ is smooth in a neighborhood of $a$ and
$M_d'(a)=0$. If $d\ge2$ is even, then, as $t\to0$,
\begin{equation}\label{eq:corner}
  M_d(a+t)=M_d(a)+q_{d/2}(a)\,\mu'(a)\,|t|+O(t^2),
  \qquad q_{d/2}(a)\,\mu'(a)>0 .
\end{equation}
In particular, for even $d$ the function $M_d$ has a strict local
minimum at $a$.
\end{proposition}

\begin{proof}
All the functions $q_i$ and hence $\mu$ are smooth near $a$ by
\eqref{eq:interior-volumes}--\eqref{eq:angular-mean}. If $i\ne d/2$,
the sign of $i-\mu(\alpha)$ is constant near $a$. For odd $d$ this
applies to every term in \eqref{eq:angular-mad}. Smoothness follows,
and the symmetry in \eqref{eq:reflection} gives $M_d'(a)=0$.

For even $d$ we first verify that the mean passes through $d/2$ with
positive derivative. Differentiating \eqref{eq:interior-volumes} gives
$q_i'(a)=(2i-d)q_i(a)$ for $1\le i\le d-1$. Equations
\eqref{eq:top-volume} and \eqref{eq:bottom-volume} give
$q_d'(a)=-q_0'(a)>0$. Since $\sum_{i=0}^d q_i'(a)=0$, it follows that
\begin{equation}\label{eq:mean-derivative}
  \mu'(a)=\sum_{i=0}^d(i-d/2)q_i'(a)
  =2\sum_{i=1}^{d-1}(i-d/2)^2q_i(a)+d q_d'(a)>0 .
\end{equation}
The sum of the terms with $i\ne d/2$ in \eqref{eq:angular-mad} is
smooth and symmetric about $a$ by \eqref{eq:reflection}. Its value
at $a+t$ is therefore $M_d(a)+O(t^2)$. The remaining term satisfies
\[
  |d/2-\mu(a+t)|\,q_{d/2}(a+t)
    =\mu'(a)\,q_{d/2}(a)\,|t|+O(t^2).
\]
Since $q_{d/2}(a)>0$ by \eqref{eq:interior-volumes}, this proves
\eqref{eq:corner}.
\end{proof}

\begin{figure}[htbp]
 \centering
 \MadPanel{5}{\MadFive}{(.5,1.0857864)}\hfill
 \MadPanel{6}{\MadSix}{(.4461492,1.1955544),(.5538508,1.1955544)}
 \caption{Mean absolute deviation $M_d(\alpha)$ as a function of the
 half-opening angle $\alpha$ for $d=5$ and $d=6$. The curves are
 computed from \eqref{eq:interior-volumes}--\eqref{eq:bottom-volume}
 and \eqref{eq:angular-mad}. The dots mark the global maxima.
 The dashed lines indicate the Lorentz angle $\pi/4$.}
 \label{fig:mad}
\end{figure}

The smaller peaks in Figure~\ref{fig:mad} illustrate why the local
argument alone does not settle the maximization problem. For odd $d$
we still have to show that no other angle gives a value as large as
$M_d(\pi/4)$. For even $d$ we have to show that there is exactly one
global maximum on each side of $\pi/4$.

\subsection{Location of the maximizing cones in even dimensions}
\label{subsec:location}

How close are the two maximizing cones to the Lorentz cone when $d$
is large and even? To answer this question we determine both the
half-opening angle and the statistical dimension of the narrower cone.
The corresponding quantities for the wider cone then follow from
\eqref{eq:reflection}.

\begin{theorem}\label{thm:even-location}
Let $d\ge2$ be even and let $\alpha_d$ be the smaller of the two
maximizing angles in Theorem~\ref{thm:mad-maximizers}\textup{(b)}.
Then the statistical dimension of $K_{\alpha_d}$ satisfies
\begin{equation}\label{eq:location-bound}
  \frac{d-1}{2}<\mu(\alpha_d)<\frac d2 .
\end{equation}
As $d\to\infty$ through the even integers, we have
\begin{align}
  \alpha_d
    &=\frac{\pi}{4}-\frac{1}{2d}+\frac{5}{12d^3}
                       +O(d^{-4}),\label{eq:angle-asymptotic}\\
  \mu(\alpha_d)
    &=\frac{d-1}{2}+\frac1d+\frac{1}{2d^2}
                       +O(d^{-3}).\label{eq:mean-asymptotic}
\end{align}
\end{theorem}

By \eqref{eq:reflection} and \eqref{eq:location-bound}, the statistical
dimension of the wider cone lies strictly between $d/2$ and $(d+1)/2$.
From \eqref{eq:angle-asymptotic} and \eqref{eq:mean-asymptotic} we obtain
\begin{align}
  (\pi/2-\alpha_d)-\alpha_d
      &=\frac1d-\frac{5}{6d^3}+O(d^{-4}),\label{eq:angle-gap}\\
  \mu(\pi/2-\alpha_d)-\mu(\alpha_d)
      &=1-\frac2d-\frac{1}{d^2}+O(d^{-3}).\label{eq:mean-gap}
\end{align}
Thus both half-opening angles approach $\pi/4$, while the statistical
dimensions approach the two half-integers on either side of $d/2$.
In particular, their difference tends to one.

\subsection{Main ideas of the proof and organization of the paper}
\label{subsec:proof-outline}

The absolute values in \eqref{eq:angular-mad} change form whenever
$\mu(\alpha)$ passes through an integer. We separate these changes
from the maximization over $\alpha$. Fix $d\ge3$ and, for each
integer $j\in\{0,\ldots,d-1\}$, define
\begin{equation}\label{eq:threshold-sum}
  F_j(\alpha):=\sum_{i=j+1}^{d}\bigl(i-\mu(\alpha)\bigr)q_i(\alpha),
      \qquad 0\le\alpha\le\pi/2 .
\end{equation}
Writing $x_+=\max\{x,0\}$, we have
\begin{equation}\label{eq:envelope}
  \frac12 M_d(\alpha)
   =\E\bigl[(V_{\K}-\mu(\alpha))_+\bigr]
   =\max_{0\le j\le d-1}F_j(\alpha).
\end{equation}
Indeed, a random variable of mean zero has positive and negative parts
with equal expectations. This proves the first equality. To prove the
second, choose $j$ so that $j\le\mu(\alpha)\le j+1$. The sum in
\eqref{eq:threshold-sum} then contains every positive term and no
negative term. If $0<\alpha<\pi/2$, all $q_i(\alpha)$ are positive,
so precisely the indices $j$ satisfying these two inequalities attain
the maximum in \eqref{eq:envelope}.

For each $j$ let
\begin{equation}\label{eq:individual-maxima}
 B_j:=\max_{0\le\alpha\le\pi/2}F_j(\alpha).
\end{equation}
It is useful to maximize each $F_j$ on the \emph{whole} interval
$[0,\pi/2]$, even at angles where a different index attains the
maximum in \eqref{eq:envelope}. Indeed, interchanging the two maxima
gives
\begin{equation}\label{eq:exchange-maxima}
  \max_{0\le\alpha\le\pi/2}M_d(\alpha)
       =2\max_{0\le j\le d-1}B_j .
\end{equation}
By \eqref{eq:reflection} and the identity
$\sum_{i=0}^d(i-\mu(\alpha))q_i(\alpha)=0$,
\begin{equation}\label{eq:threshold-reflection}
  F_j(\pi/2-\alpha)=F_{d-1-j}(\alpha),\qquad B_j=B_{d-1-j}.
\end{equation}

The main step is to prove that the maxima $B_j$ increase strictly
as $j$ approaches the center from the left. More precisely, with
$k=\lfloor(d-1)/2\rfloor$, we prove in
Theorem~\ref{thm:ordered-maxima} that
\begin{equation}\label{eq:branch-order}
  B_j<B_{j+1}\qquad\text{for every }0\le j<k .
\end{equation}
For $d=2m+1$ the only index attaining the maximum in
\eqref{eq:exchange-maxima} is therefore $j=m$. For $d=2m$ there are
exactly two such indices, $j=m-1$ and $j=m$.

Why is a comparison of the maxima necessary? At the same angle,
the difference of the two sums is
\begin{equation}\label{eq:neighbor-difference}
 F_{j+1}(\alpha)-F_j(\alpha)
   =\bigl(\mu(\alpha)-j-1\bigr)q_{j+1}(\alpha).
\end{equation}
For $0\le j<k$ and $j<\mu(\alpha)<j+1$, equation
\eqref{eq:neighbor-difference} gives $F_{j+1}(\alpha)<F_j(\alpha)$.
This inequality goes in the opposite direction to
\eqref{eq:branch-order}. The idea is to allow the two angles to differ.

To see how to choose the second angle, put $u=\sin^2\alpha$ and
$\nu=1+(d-2)u$. Define $T_0(u)=T_d(u)=0$ and
\begin{equation}\label{eq:terms}
 T_i(u):=\frac{\Gamma(d/2)}{\Gamma(i/2)\Gamma((d-i)/2)}
           u^{i/2}(1-u)^{(d-i)/2},\qquad 1\le i\le d-1.
\end{equation}
By \eqref{eq:interior-volumes} and the identity
$\Gamma(x+1)=x\Gamma(x)$, we have
\begin{equation}\label{eq:cancellation}
 (i-\nu)q_i(\alpha)=T_{i-1}(u)-T_{i+1}(u),
 \qquad 1\le i\le d-1 .
\end{equation}
Summing \eqref{eq:cancellation} over $j<i<d$ leaves
$T_j(u)+T_{j+1}(u)-T_{d-1}(u)$ on the right. To recover
\eqref{eq:threshold-sum}, we include the term with $i=d$ and replace
$\nu$ by the true mean $\mu(\alpha)$. Thus
\begin{align}
  F_j(\alpha)&=T_j(u)+T_{j+1}(u)+R_j(u),\label{eq:decomposition}\\
  R_j(u)&=(d-\nu)q_d(\alpha)-T_{d-1}(u)
    +\bigl(\nu-\mu(\alpha)\bigr)\sum_{i=j+1}^{d}q_i(\alpha).
    \label{eq:remainder}
\end{align}
In Section~\ref{sec:decomposition} we estimate
\eqref{eq:remainder} using the spherical cap integrals
\eqref{eq:top-volume} and \eqref{eq:bottom-volume}.

Where can $F_j$ attain its maximum? Each function $T_i$ with
$1\le i\le d-1$ has its maximum at $u=i/d$ by \eqref{eq:terms}.
Thus, for $1\le j\le d-2$, the two terms $T_j$ and $T_{j+1}$ in
\eqref{eq:decomposition} increase together up to $j/d$ and decrease
together from $(j+1)/d$ onwards. In Section~\ref{sec:localization}
we show that adding $R_j$ preserves both monotonicity properties.
In fact, Theorem~\ref{thm:localization} gives, for every
$j\in\{0,\ldots,d-1\}$, including the two endpoint indices,
\begin{equation}\label{eq:intro-maximizing-interval}
 F_j(\alpha)=B_j
 \quad\Longrightarrow\quad
 \frac jd<\sin^2\alpha<\frac{j+1}{d}.
\end{equation}
In particular, every angle attaining $B_j$ is smaller than every
angle attaining $B_{j+1}$. Figure~\ref{fig:five-functions} illustrates
\eqref{eq:intro-maximizing-interval} for $d=5$. To establish
\eqref{eq:branch-order}, we still have to compare the values of the
maxima.

Fix $0\le j<k$. The expressions in \eqref{eq:decomposition} for
$F_j$ and $F_{j+1}$ share the term $T_{j+1}$. Its maximum is at
the common endpoint $(j+1)/d$ of the intervals for $j$ and $j+1$ in
\eqref{eq:intro-maximizing-interval}. We therefore reflect the
argument $u$ about this endpoint. For \emph{every}
$u\in[j/d,(j+1)/d]$, put
\begin{equation}\label{eq:reflected-argument}
 u_*:=\frac{2(j+1)}d-u,\qquad
 \frac{j+1}{d}\le u_*\le\frac{j+2}{d},\qquad
 \alpha_*:=\arcsin\sqrt{u_*}.
\end{equation}
Theorem~\ref{thm:pointwise-comparison} in Section~\ref{sec:comparison}
shows that for $\alpha=\arcsin\sqrt u$ we have
\begin{equation}\label{eq:intro-comparison}
 F_j(\alpha)<T_{j+1}(u_*)+T_{j+2}(u_*)<F_{j+1}(\alpha_*).
\end{equation}
In other words, even after we omit the positive remainder
$R_{j+1}(u_*)$ from $F_{j+1}(\alpha_*)$, the two terms that remain
already exceed $F_j(\alpha)$. For $1\le j<k$ we prove this by
showing that $T_{j+1}(u_*)\ge T_{j+1}(u)$ and that
$T_{j+2}(u_*)-T_j(u)>R_j(u)$. For $j=0$ we use the same reflection
and estimate $R_0$ separately, since $T_0$ vanishes identically.
Figure~\ref{fig:reflected-functions} illustrates
\eqref{eq:intro-comparison} for $d=7$ and $j=2$.

Now choose any angle $\alpha$ attaining $B_j$. By
\eqref{eq:intro-maximizing-interval} we can apply
\eqref{eq:intro-comparison} at $u=\sin^2\alpha$. This gives
\[
 B_j=F_j(\alpha)<F_{j+1}(\alpha_*)\le B_{j+1}.
\]
It suffices to evaluate $F_{j+1}$ at this one angle, whether or not
it maximizes $F_{j+1}$.

It remains to determine the angles maximizing $M_d$. By
\eqref{eq:envelope} and \eqref{eq:exchange-maxima}, an angle
maximizes $M_d$ if and only if at that angle some $F_j$ attains
the largest of the numbers $B_0,\ldots,B_{d-1}$. In view of
\eqref{eq:central-reduction}, it would suffice to prove that $F_k$
is strictly concave in $\alpha$ on the interval defined by
$k/d\le\sin^2\alpha\le1/2$.

In Section~\ref{sec:classification} we prove a stronger result.
By Theorem~\ref{thm:strict-concavity}, for every $j=0,\ldots,d-1$
the function $F_j$ is strictly concave in the angle $\alpha$ on
the entire interval
\[
 I_j:=\left[\arcsin\sqrt{j/d},\,\arcsin\sqrt{(j+1)/d}\right].
\]
Since \eqref{eq:intro-maximizing-interval} places all maximizing
angles of $F_j$ in the interior of $I_j$, there is exactly one such
angle, denoted by $\beta_j$. The function $F_j$ increases strictly
up to $\beta_j$ and decreases strictly thereafter. By
\eqref{eq:threshold-reflection}, uniqueness gives
$\beta_{d-1-j}=\pi/2-\beta_j$.

For odd $d$ the only index with the largest maximum is $k=(d-1)/2$.
Since $d-1-k=k$, we obtain $\beta_k=\pi/4$. For even $d$ the two
indices are $k$ and $k+1$. The intervals $I_k$ and $I_{k+1}$ have
the common endpoint $\pi/4$, so $\beta_k<\pi/4<\beta_{k+1}$ and
$\beta_{k+1}=\pi/2-\beta_k$. Thus $\alpha_d=\beta_k$ for even
$d\ge4$. Together with \eqref{eq:fixed-mad} and
Example~\ref{ex:plane}, this proves Theorem~\ref{thm:mad-maximizers}.

Finally, Theorem~\ref{thm:mean-at-peak} in Section~\ref{sec:asymptotics}
locates the statistical dimension $\mu(\beta_j)$ for every $j$.
It lies strictly between $j+1/2$ and $d/2$ unless the two numbers
coincide, in which case $\mu(\beta_j)=d/2$. For even $d=2m\ge4$,
taking $j=m-1$ gives \eqref{eq:location-bound}. We then use
$F_{m-1}'(\alpha_d)=0$ to derive an equation for $\cos(2\alpha_d)$
and obtain the expansions \eqref{eq:angle-asymptotic} and
\eqref{eq:mean-asymptotic} in Theorem~\ref{thm:even-location}.

\section{The functions \texorpdfstring{$F_j$}{Fj} and the contributions
of the two spherical caps}\label{sec:decomposition}

\subsection{The ordering of the maxima \texorpdfstring{$B_j$}{Bj}}
\label{subsec:ordering}

Throughout Sections~\ref{sec:decomposition}--\ref{sec:classification}
we assume that $d\ge3$. The case $d=2$ was settled in
Example~\ref{ex:plane}. For the circular cone $K_\alpha$, write
$q_i(\alpha)=\PP\{V_{\K}=i\}$ and $\mu(\alpha)=\E V_{\K}$. Recall
from \eqref{eq:threshold-sum} and \eqref{eq:individual-maxima} that
for $j=0,\ldots,d-1$,
\[
 F_j(\alpha)=\sum_{i=j+1}^{d}\bigl(i-\mu(\alpha)\bigr)q_i(\alpha),
 \qquad
 B_j=\max_{0\le\alpha\le\pi/2}F_j(\alpha).
\]
Our first objective is to prove the following theorem.

\begin{theorem}\label{thm:ordered-maxima}
Let $d\ge3$ and put $k=\lfloor(d-1)/2\rfloor$. Then
\begin{equation}\label{eq:ordered-maxima}
 B_0<B_1<\cdots<B_k,
 \qquad B_j=B_{d-1-j}\quad(0\le j\le d-1).
\end{equation}
\end{theorem}

The symmetry in \eqref{eq:ordered-maxima} follows from
\eqref{eq:threshold-reflection}. To find the largest value in
\eqref{eq:exchange-maxima}, it would suffice to show that $B_j<B_k$
for every $j<k$. Theorem~\ref{thm:ordered-maxima} gives the order of
all the maxima. For example, in dimensions five and six it gives,
respectively,
\[
 B_0=B_4<B_1=B_3<B_2,
 \qquad
 B_0=B_5<B_1=B_4<B_2=B_3.
\]

Why allow the angles for $F_j$ and $F_{j+1}$ to differ?
By \eqref{eq:neighbor-difference}, if $j<\mu(\alpha)<j+1$, then
$F_{j+1}(\alpha)<F_j(\alpha)$. To prove $B_j<B_{j+1}$, it suffices to
find, for \emph{one} angle $\alpha$ attaining $B_j$, an angle
$\alpha_*$ such that $F_{j+1}(\alpha_*)>F_j(\alpha)$.

We first estimate the contribution of the two spherical caps to
$F_j$. Theorem~\ref{thm:localization} then places \emph{every}
maximizer of $F_j$ in the interval $j/d<\sin^2\alpha<(j+1)/d$.
In Section~\ref{sec:comparison} we reflect $u=\sin^2\alpha$ as in
\eqref{eq:reflected-argument}. For every $0\le j<k$, including $j=0$,
Theorem~\ref{thm:pointwise-comparison} gives the stronger comparison
\eqref{eq:intro-comparison} on the entire closed interval
$[j/d,(j+1)/d]$. We deduce Theorem~\ref{thm:ordered-maxima} at the
beginning of that section.

\subsection{An exact representation of the functions
\texorpdfstring{$F_j$}{Fj}}\label{subsec:exact-representation}

We use the variables
\begin{equation}\label{eq:angle-variables}
 u=\sin^2\alpha,\qquad v=1-u=\cos^2\alpha,\qquad
 \nu(u)=1+(d-2)u.
\end{equation}
We write $q_i$, $\mu$ and $F_j$ as functions of $\alpha=\arcsin\sqrt u$,
and $T_i$ and $R_j$ as functions of $u$.

Recall from \eqref{eq:terms} that $T_0(u)=T_d(u)=0$ and
\[
 T_i(u)=\frac{\Gamma(d/2)}{\Gamma(i/2)\Gamma((d-i)/2)}
              u^{i/2}v^{(d-i)/2},\qquad 1\le i\le d-1.
\]
We will use the tail probabilities
\begin{equation}\label{eq:tail-probability}
 P_j(\alpha):=\PP\{V_{\K}>j\}=\sum_{i=j+1}^{d}q_i(\alpha),
 \qquad 0\le j\le d-1.
\end{equation}
The first two terms in \eqref{eq:remainder} involve $q_d(\alpha)$ and
$T_{d-1}(u)$. For the opposite cap the corresponding expression is
\begin{equation}\label{eq:cap-function}
 e(u):=\nu(u)q_0(\alpha)-T_1(u),\qquad 0\le u\le1.
\end{equation}
Replacing $\alpha$ by $\pi/2-\alpha$ interchanges $u$ and $v$.
Since $\nu(v)=d-\nu(u)$, $q_0(\pi/2-\alpha)=q_d(\alpha)$ and
$T_1(v)=T_{d-1}(u)$, we obtain
\begin{equation}\label{eq:opposite-cap}
 e(v)=\bigl(d-\nu(u)\bigr)q_d(\alpha)-T_{d-1}(u).
\end{equation}

\begin{proposition}\label{prop:cap-decomposition}
For $0\le\alpha\le\pi/2$ and $j\in\{0,\ldots,d-1\}$, we have
\begin{align}
 \mu(\alpha)&=\nu(u)-e(u)+e(v),\label{eq:mean-cap}\\
 F_j(\alpha)&=T_j(u)+T_{j+1}(u)+R_j(u),\label{eq:tail-cap}\\
 R_j(u)&=e(u)P_j(\alpha)+e(v)\bigl(1-P_j(\alpha)\bigr).
 \label{eq:cap-combination}
\end{align}
\end{proposition}

\begin{proof}
First we explain the choice of $\nu(u)$. For $1\le i\le d-1$,
\eqref{eq:interior-volumes} and \eqref{eq:terms} give
\begin{equation}\label{eq:adjacent-terms}
 T_{i-1}(u)=(i-1)vq_i(\alpha),\qquad
 T_{i+1}(u)=(d-i-1)u q_i(\alpha).
\end{equation}
Indeed, for $2\le i\le d-1$ and $0<u<1$, the first identity follows
by taking the ratio
\[
 \frac{T_{i-1}(u)}{q_i(\alpha)}
   =2v\,\frac{\Gamma((i+1)/2)}{\Gamma((i-1)/2)}
   =(i-1)v.
\]
For $i=1$ the first identity in \eqref{eq:adjacent-terms} reads $T_0(u)=0$.
Replacing $i$ by $d-i$ and interchanging $u$ and $v$ gives the second
identity. Both extend to $u=0$ and $u=1$ by continuity.

Since $(i-1)v-(d-i-1)u=i-\nu(u)$, subtraction in
\eqref{eq:adjacent-terms} gives \eqref{eq:cancellation}. Summing yields
\begin{align}
 \sum_{i=j+1}^{d-1}\bigl(i-\nu(u)\bigr)q_i(\alpha)
   &=\sum_{\ell=j}^{d-2}T_\ell(u)
       -\sum_{\ell=j+2}^{d}T_\ell(u) \notag\\
   &=T_j(u)+T_{j+1}(u)-T_{d-1}(u).
   \label{eq:interior-tail}
\end{align}
Here $T_d(u)=0$. For $j=d-1$ the sum on the left is empty and
both sides vanish. Adding the term with $i=d$ and using
\eqref{eq:opposite-cap} gives
\begin{equation}\label{eq:tail-nu}
 \sum_{i=j+1}^{d}\bigl(i-\nu(u)\bigr)q_i(\alpha)
   =T_j(u)+T_{j+1}(u)+e(v).
\end{equation}

To compute the mean, take $j=0$ in \eqref{eq:tail-nu} and add the
missing term $-\nu(u)q_0(\alpha)$ corresponding to $i=0$. Since
$T_0(u)=0$ and the probabilities sum to one, we get
\[
 \mu(\alpha)-\nu(u)
    =T_1(u)+e(v)-\nu(u)q_0(\alpha)
    =e(v)-e(u).
\]
This proves \eqref{eq:mean-cap}. Finally, replacing $\nu(u)$ by
$\mu(\alpha)$ in the sum on the left of \eqref{eq:tail-nu} adds
$\bigl(\nu(u)-\mu(\alpha)\bigr)P_j(\alpha)$. Thus
\[
 F_j(\alpha)=T_j(u)+T_{j+1}(u)+e(v)
               +\bigl(e(u)-e(v)\bigr)P_j(\alpha),
\]
which proves \eqref{eq:tail-cap} and \eqref{eq:cap-combination}.
\end{proof}

The advantage of \eqref{eq:cap-combination} is that $R_j(u)$ is a
convex combination of $e(u)$ and $e(v)$. The index $j$ enters only
through the weights. Hence bounds on $e$ will give bounds on $R_j$
for all $j$ at once.

We will also need the derivative of $P_j$. Here the same cancellation
leaves exactly the two terms $T_j(u)$ and $T_{j+1}(u)$.

\begin{lemma}\label{lem:tail-derivative}
For $0<\alpha<\pi/2$ and $0\le j\le d-1$,
\begin{equation}\label{eq:tail-derivative}
 \sqrt{uv}\,P_j'(\alpha)=T_j(u)+T_{j+1}(u).
\end{equation}
\end{lemma}

\begin{proof}
For $1\le i\le d-1$, differentiating
\eqref{eq:interior-volumes} with respect to $\alpha$ gives
\begin{equation}\label{eq:interior-angular-derivative}
 \sqrt{uv}\,q_i'(\alpha)
   =\bigl((i-1)v-(d-i-1)u\bigr)q_i(\alpha)
   =\bigl(i-\nu(u)\bigr)q_i(\alpha).
\end{equation}
For the last probability, \eqref{eq:top-volume} and \eqref{eq:terms}
give
\begin{equation}\label{eq:top-angular-derivative}
 \sqrt{uv}\,q_d'(\alpha)
  =\frac{\Gamma(d/2)}{\sqrt{\pi}\,\Gamma((d-1)/2)}
     u^{(d-1)/2}v^{1/2}=T_{d-1}(u).
\end{equation}
Summing \eqref{eq:interior-angular-derivative} over $j<i<d$ and
using \eqref{eq:interior-tail} leaves
$T_j(u)+T_{j+1}(u)-T_{d-1}(u)$. The last term cancels upon adding
\eqref{eq:top-angular-derivative}.
\end{proof}

\subsection{Properties of the function \texorpdfstring{$e$}{e} and
bounds for the statistical dimension}\label{subsec:cap-properties}

The definition \eqref{eq:cap-function} expresses $e(u)$ as a difference
of two nonnegative terms. To determine its sign, we will write both
terms as integrals over the same interval. Put
\begin{equation}\label{eq:cap-constant}
 c_d:=\frac{\Gamma(d/2)}{\sqrt{\pi}\,\Gamma((d-1)/2)}.
\end{equation}
Making the substitution $x=\cos\beta$ in \eqref{eq:bottom-volume}
and taking $i=1$ in \eqref{eq:terms}, we obtain
\begin{equation}\label{eq:cap-and-first-term}
 q_0(\alpha)=c_d\int_{\sqrt u}^1(1-x^2)^{(d-3)/2}\dd x,
 \qquad
 T_1(u)=c_d\sqrt u\,(1-u)^{(d-1)/2}.
\end{equation}

\begin{lemma}\label{lem:cap-integral}
For $0<u<1$ we have
\begin{align}
 e(u)&=c_d\int_{\sqrt u}^1
             \left(1-\frac{u}{x^2}\right)(1-x^2)^{(d-3)/2}\dd x,
          \label{eq:cap-integral}\\
 e'(u)&=-c_d\int_{\sqrt u}^1
             \frac{(1-x^2)^{(d-3)/2}}{x^2}\dd x,
          \label{eq:cap-derivative}\\
 e''(u)&=\frac{c_d}{2}u^{-3/2}(1-u)^{(d-3)/2}.
          \label{eq:cap-second-derivative}
\end{align}
The function $e$ is continuous, strictly decreasing and strictly convex
on $[0,1]$, with $e(0)=1/2$ and $e(1)=0$. Its second derivative
is strictly decreasing on $(0,1)$.
\end{lemma}

\begin{proof}
To express $T_1(u)$ as an integral, observe that
\[
 \frac{\mathrm d}{\mathrm dx}
  \left(\frac{(1-x^2)^{(d-1)/2}}{x}\right)
   =-\left(\frac{1}{x^2}+d-2\right)(1-x^2)^{(d-3)/2}.
\]
Integrating from $\sqrt u$ to $1$ and multiplying by $c_d u$ gives
\begin{equation}\label{eq:first-term-integral}
 T_1(u)=(d-2)u q_0(\alpha)
       +c_d u\int_{\sqrt u}^1\frac{(1-x^2)^{(d-3)/2}}{x^2}\dd x .
\end{equation}
When we subtract \eqref{eq:first-term-integral} from
$\nu(u)q_0(\alpha)$, the coefficient of $q_0(\alpha)$ becomes
$\nu(u)-(d-2)u=1$. Substituting \eqref{eq:cap-and-first-term}
for $q_0(\alpha)$ proves \eqref{eq:cap-integral}.

The integrand in \eqref{eq:cap-integral} vanishes at $x=\sqrt u$.
Thus the moving lower limit contributes zero to the first derivative,
which gives \eqref{eq:cap-derivative}. In \eqref{eq:cap-derivative}
only the lower limit depends on $u$. Its derivative is $1/(2\sqrt u)$,
giving \eqref{eq:cap-second-derivative}.

Continuity and the endpoint values follow from \eqref{eq:cap-function}
and \eqref{eq:cap-and-first-term}, since $q_0(0)=1/2$ and
$q_0(\pi/2)=0$. On $(0,1)$ we have $e'(u)<0$ and $e''(u)>0$.
Moreover, $u^{-3/2}$ is strictly decreasing and $(1-u)^{(d-3)/2}$
is positive and nonincreasing because $d\ge3$. This proves the
assertions about monotonicity and convexity.
\end{proof}

We record two consequences for $R_j$. First, $e(u)$ and $e(v)$ are
both positive for $0<u<1$, so \eqref{eq:cap-combination} gives
\begin{equation}\label{eq:remainder-positive}
 R_j(u)>0 \qquad (0<u<1,\ 0\le j\le d-1).
\end{equation}
Second, for $0<u\le1/2$ we have $u\le v$ and hence $e(v)\le e(u)$.
Thus
\begin{equation}\label{eq:remainder-between}
 0<e(1-u)\le R_j(u)\le e(u)
       \qquad (0<u\le1/2,\ 0\le j\le d-1).
\end{equation}
Both comparisons with $R_j(u)$ are strict for $0<u<1/2$, since
$0<P_j(\alpha)<1$. At $u=1/2$ all the remainders equal $e(1/2)$.

We next use \eqref{eq:mean-cap} to estimate the statistical dimension.
Here the variable with respect to which we differentiate matters.
We write
\begin{equation}\label{eq:mean-u}
 \widehat\mu(u):=\mu(\arcsin\sqrt u)
      =1+(d-2)u-e(u)+e(1-u),\qquad 0\le u\le1 .
\end{equation}

\begin{proposition}\label{prop:mean-bounds}
The function $\widehat\mu$ is strictly concave on $[0,1/2]$ and
satisfies
\begin{equation}\label{eq:mean-bounds}
 \frac12+(d-1)u\le\widehat\mu(u)\le 1+(d-2)u,
       \qquad 0\le u\le\frac12.
\end{equation}
Equality in the lower bound holds precisely at $u=0$ and $u=1/2$.
Equality in the upper bound holds precisely at $u=1/2$.
Moreover,
\begin{equation}\label{eq:mean-slope}
 \widehat\mu'(u)>d-2,\qquad 0<u<1 .
\end{equation}
\end{proposition}

\begin{proof}
Differentiating \eqref{eq:mean-u} gives
\begin{align}
 \widehat\mu'(u)&=d-2-e'(u)-e'(1-u),\label{eq:mean-u-first}\\
 \widehat\mu''(u)&=-e''(u)+e''(1-u).\label{eq:mean-u-second}
\end{align}
Since $e'(u)<0$ and $e'(1-u)<0$, \eqref{eq:mean-u-first} gives
\eqref{eq:mean-slope}. For $0<u<1/2$, Lemma~\ref{lem:cap-integral}
gives $e''(u)>e''(1-u)$. Hence
$\widehat\mu''(u)<0$ by \eqref{eq:mean-u-second}. Together with
continuity at the endpoints this proves strict concavity on $[0,1/2]$.

By \eqref{eq:mean-u}, $\widehat\mu(0)=1/2$ and
$\widehat\mu(1/2)=d/2$. The line through the corresponding points
on the graph has slope $(d/2-1/2)/(1/2)=d-1$. Strict concavity
places the graph strictly above this line for $0<u<1/2$, proving
the lower bound and its equality cases. The upper bound follows
directly from \eqref{eq:mean-u}, since $e(u)\ge e(1-u)$ for
$0\le u\le1/2$, with equality only at $u=1/2$.
\end{proof}

\subsection{An upper bound for the remainder
\texorpdfstring{$R_j(u)$}{Rj(u)}}\label{subsec:remainder-bound}

The comparison of $F_j$ and $F_{j+1}$ in
Section~\ref{sec:comparison} will require an upper bound on
$R_j(u)$ relative to $T_j(u)$. By \eqref{eq:remainder-between} it
suffices to bound $e(u)$ for $0<u\le1/2$. We first compare it with
$T_1(u)$, the term that appears in its definition. This comparison
will hold on the entire interval $0<u<1$.

\begin{proposition}\label{prop:remainder-bound}
For $d\ge3$ and $0<u<1$,
\begin{equation}\label{eq:cap-bound}
 0<e(u)<\frac{1-u}{(3d-5)u}\,T_1(u).
\end{equation}
Consequently, for $0\le j\le d-1$ and $0<u\le1/2$,
\begin{equation}\label{eq:remainder-bound}
 0<R_j(u)<\frac{1-u}{(3d-5)u}\,T_1(u).
\end{equation}
\end{proposition}

\begin{proof}
The main step is to divide $e(u)$ by $\nu(u)$ before differentiating.
This eliminates $q_0(\alpha)$ from the derivative. Indeed,
\eqref{eq:cap-derivative} and \eqref{eq:first-term-integral} give
\begin{equation}\label{eq:cap-first-identity}
 e'(u)=(d-2)q_0(\alpha)-\frac{T_1(u)}{u}.
\end{equation}
Multiplying by $\nu(u)$ and subtracting $(d-2)e(u)$, we obtain from
\eqref{eq:cap-function}
\begin{equation}\label{eq:cap-differential}
 \nu(u)e'(u)-(d-2)e(u)
   =\left(d-2-\frac{\nu(u)}{u}\right)T_1(u)
   =-\frac{T_1(u)}{u}.
\end{equation}
Thus, if $G(u):=e(u)/\nu(u)$, then
\begin{equation}\label{eq:normalized-cap-derivative}
 -G'(u)=\frac{T_1(u)}{u\nu(u)^2}
       =\frac{c_d(1-u)^{(d-1)/2}}{\sqrt u\,\nu(u)^2}.
\end{equation}

Dividing the proposed upper bound for $e(u)$ in \eqref{eq:cap-bound}
by $\nu(u)$ shows that we need to compare $G(u)$ with a constant
multiple of
\begin{equation}\label{eq:cap-comparison-function}
 H(u):=\frac{(1-u)T_1(u)}{u\nu(u)}
      =\frac{c_d(1-u)^{(d+1)/2}}{\sqrt u\,\nu(u)}.
\end{equation}
To see where the constant $3d-5$ comes from, observe that
$H(1)=G(1)=0$. Any lower bound for $(-H')/(-G')$ on $(0,1)$
therefore gives the same lower bound for $H/G$ by integration,
since $-G'$ is positive. Logarithmic differentiation of
\eqref{eq:cap-comparison-function} gives
\[
 -\frac{H'(u)}{H(u)}
   =\frac{d+1}{2(1-u)}+\frac{1}{2u}+\frac{d-2}{\nu(u)}.
\]
Since $H(u)/(-G'(u))=(1-u)\nu(u)$, we obtain
\begin{align}
 \frac{-H'(u)}{-G'(u)}
  &=\frac{(1+du)\nu(u)}{2u}+(d-2)(1-u) \notag\\
  &=d-1+\frac{\nu(u)^2}{2u} \notag\\
  &=3d-5+\frac{\bigl(1-(d-2)u\bigr)^2}{2u}.
  \label{eq:cap-derivative-ratio}
\end{align}
For the second equality we used $1+du=\nu(u)+2u$. The last
equality follows from $(1+x)^2=4x+(1-x)^2$ with $x=(d-2)u$.

Since $-G'(u)>0$, \eqref{eq:cap-derivative-ratio} gives
$-H'(u)\ge(3d-5)(-G'(u))$. Equality can occur only at $u=1/(d-2)$.
The inequality is therefore strict after integration over any
interval $[u,1]$ with $0<u<1$. We obtain
\[
 H(u)=\int_u^1\bigl(-H'(t)\bigr)\dd t
    >(3d-5)\int_u^1\bigl(-G'(t)\bigr)\dd t
    =(3d-5)G(u).
\]
Substituting the definitions of $G$ and $H$ proves the upper bound
in \eqref{eq:cap-bound}. Positivity follows from
\eqref{eq:cap-integral}, and \eqref{eq:remainder-bound} now follows
from \eqref{eq:remainder-between}.
\end{proof}

We conclude with the form of the estimate used in
Section~\ref{sec:comparison}. Suppose that $1\le j\le\lfloor d/2\rfloor$
and $j/d\le u\le1/2$. Then $T_j(u)>0$ and
$(1-u)/u\le(d-j)/j$. Dividing \eqref{eq:remainder-bound} by $T_j(u)$
gives
\begin{equation}\label{eq:relative-remainder}
 \frac{R_j(u)}{T_j(u)}
   <\frac{d-j}{j(3d-5)}\,\frac{T_1(u)}{T_j(u)} .
\end{equation}
By \eqref{eq:terms}, the only factor on the right of
\eqref{eq:relative-remainder} that can depend on $u$ is
\begin{equation}\label{eq:first-term-ratio}
 \frac{T_1(u)}{T_j(u)}
   =\frac{\Gamma(j/2)\Gamma((d-j)/2)}
          {\sqrt{\pi}\,\Gamma((d-1)/2)}
     \left(\frac{1-u}{u}\right)^{(j-1)/2}.
\end{equation}
This ratio equals one for $j=1$ and decreases with $u$ for $j>1$.
In Section~\ref{sec:localization} we show why it suffices
to consider $j/d\le u\le1/2$ when comparing $B_j$ and $B_{j+1}$
for $1\le j<k$.


\section{The angles at which the functions \texorpdfstring{$F_j$}{Fj}
attain their maxima}\label{sec:localization}

\subsection{Statement of the theorem and the idea of its proof}
\label{subsec:intervals}

Recall from \eqref{eq:threshold-sum} and \eqref{eq:individual-maxima} that
\[
 F_j(\alpha)=\sum_{i=j+1}^{d}\bigl(i-\mu(\alpha)\bigr)q_i(\alpha),
 \qquad B_j=\max_{0\le\alpha\le\pi/2}F_j(\alpha).
\]
Here $q_i(\alpha)=\PP\{V_{\K}=i\}$ and $\mu(\alpha)=\E V_{\K}$.
We use $u=\sin^2\alpha$, $v=1-u$ and $\nu(u)=1+(d-2)u$ as in
\eqref{eq:angle-variables}. Dividing $[0,1]$ into $d$ equal intervals
in the variable $u$ gives a separate interval for each of the $d$
maximization problems.

\begin{theorem}\label{thm:localization}
Let $d\ge3$, $j\in\{0,\ldots,d-1\}$ and $0\le\alpha\le\pi/2$. Then
\begin{align}
 F_j'(\alpha)&>0
   &&\text{if}\quad 0<\sin^2\alpha\le\frac jd,
         \label{eq:increasing-before}\\
 F_j'(\alpha)&<0
   &&\text{if}\quad \frac{j+1}{d}\le\sin^2\alpha<1.
         \label{eq:decreasing-after}
\end{align}
In particular, every $\alpha\in[0,\pi/2]$ satisfying
$F_j(\alpha)=B_j$ also satisfies
\begin{equation}\label{eq:maximizing-interval}
 \frac jd<\sin^2\alpha<\frac{j+1}{d}.
\end{equation}
\end{theorem}

For example, if $d=5$, every maximizing angle of $F_1$ satisfies
$1/5<u<2/5$, and every maximizing angle of $F_2$ satisfies
$2/5<u<3/5$. Figure~\ref{fig:five-functions} illustrates the result
for all five functions. Since $\alpha\mapsto\sin^2\alpha$ is strictly
increasing on $[0,\pi/2]$, every maximizing angle of $F_j$ is smaller
than every maximizing angle of $F_{j+1}$. In
Theorem~\ref{thm:strict-concavity} we shall prove that $F_j$ is
strictly concave in $\alpha$ on the interval defined by
$j/d\le\sin^2\alpha\le(j+1)/d$. Thus each $F_j$ has a unique
maximizing angle.

\begin{figure}[htbp]
 \centering
 \FiveFunctions
 \caption{The five functions $F_j(\alpha)$ for $d=5$, plotted against
 $u=\sin^2\alpha$ using \eqref{eq:interior-volumes}--\eqref{eq:bottom-volume}
 and \eqref{eq:threshold-sum}. The dashed lines divide $[0,1]$ into
 fifths. The dots mark the maxima.}
 \label{fig:five-functions}
\end{figure}

To see why the fractions in \eqref{eq:maximizing-interval} occur,
recall from \eqref{eq:tail-cap} that
\begin{equation}\label{eq:sum-two-terms}
 F_j(\alpha)=S_j(u)+R_j(u),\qquad S_j(u):=T_j(u)+T_{j+1}(u).
\end{equation}
For $1\le i\le d-1$, differentiation of \eqref{eq:terms} gives
\begin{equation}\label{eq:term-derivative}
 2uv\,T_i'(u)=(i-du)T_i(u),\qquad 0<u<1.
\end{equation}
Thus, for $1\le j\le d-2$, the derivative of $S_j$ is positive
on $(0,j/d]$ and negative on $[(j+1)/d,1)$. At $u=j/d$ only $T_j'$
vanishes, and at $u=(j+1)/d$ only $T_{j+1}'$ vanishes. We must show that the contribution of
$R_j$ to the derivative preserves these signs.

\pagebreak[3]

For the indices $1\le j\le d-2$, it suffices to prove
\eqref{eq:increasing-before}. Indeed, by \eqref{eq:threshold-reflection}
we have $F_j(\alpha)=F_{d-1-j}(\pi/2-\alpha)$, so
\begin{equation}\label{eq:derivative-reflection}
 F_j'(\alpha)=-F_{d-1-j}'(\pi/2-\alpha).
\end{equation}
If $(j+1)/d\le u<1$, then $0<\sin^2(\pi/2-\alpha)=1-u\le(d-1-j)/d$.
Hence \eqref{eq:increasing-before} for the index $d-1-j$ implies
\eqref{eq:decreasing-after} for $j$. For $j=0$ and $j=d-1$, one of
the two terms in $S_j$ vanishes identically. We treat these cases
in Subsection~\ref{subsec:endpoint-indices}.

\subsection{Log-concavity and a bound for the tail probabilities}
\label{subsec:tail-bounds}

By \eqref{eq:cap-combination}, the remainder is
\[
 R_j(u)=e(u)P_j(\alpha)+e(v)\bigl(1-P_j(\alpha)\bigr),
 \qquad P_j(\alpha)=\sum_{i=j+1}^{d}q_i(\alpha).
\]
Here $e(u)=\nu(u)q_0(\alpha)-T_1(u)$ by \eqref{eq:cap-function}.
Since $e'(u)<0$, differentiating the first product introduces a
negative term proportional to $P_j(\alpha)$. We will bound its
magnitude in terms of $T_{j+1}(u)$. We first relate $T_{j+1}(u)$
to the probability $q_{j+1}(\alpha)$ and then compare the entire
tail $P_j(\alpha)$ with this first probability.

\begin{lemma}\label{lem:gamma-ratio}
For $x>0$ put
\begin{equation}\label{eq:gamma-ratio}
 h(x):=\frac{\Gamma((x+1)/2)}{\Gamma(x/2)}.
\end{equation}
Then $h$ is strictly log-concave on $(0,\infty)$ and
$h(x)\le\sqrt{x/2}$. The function $h(x)/\sqrt x$ is strictly
increasing and $h(x+1)/\sqrt x$ is strictly decreasing.
\end{lemma}

\begin{proof}
The beta integral gives
\[
 \frac1{h(x)}=\frac1{\sqrt\pi}
   \int_0^1 t^{x/2-1}(1-t)^{-1/2}\dd t.
\]
For $x,y>0$ and $0<\lambda<1$, the integrand at
$\lambda x+(1-\lambda)y$ is the product of the integrands at $x$
and $y$ raised to the powers $\lambda$ and $1-\lambda$, respectively.
By H\"older's inequality the reciprocal of $h$ is log-convex.
The inequality is strict for $x\ne y$, since the ratio of the two
integrands is $t^{(x-y)/2}$ and is therefore nonconstant.

It follows that $\log h(x+1)-\log h(x)$ is strictly decreasing in
$x$. Also, $\Gamma(x/2+1)=(x/2)\Gamma(x/2)$ gives
\begin{equation}\label{eq:gamma-ratio-product}
 h(x)h(x+1)=x/2.
\end{equation}
Consequently,
\[
 \frac{h(x)}{\sqrt x}=\sqrt{\frac{h(x)}{2h(x+1)}},
 \qquad
 \frac{h(x+1)}{\sqrt x}=\sqrt{\frac{h(x+1)}{2h(x)}}.
\]
These identities give the two monotonicity assertions. Finally,
log-convexity of the Gamma function gives
$\Gamma((x+1)/2)^2\le\Gamma(x/2)\Gamma(x/2+1)$.
Thus $h(x)^2\le x/2$.
\end{proof}

For later use, recall from \eqref{eq:cap-constant} that
$c_d=h(d-1)/\sqrt\pi$. Applying Lemma~\ref{lem:gamma-ratio} at $d-1$
and at $d-2$, and using \eqref{eq:gamma-ratio-product}, we obtain
\begin{equation}\label{eq:cap-constant-bounds}
 \frac{d-2}{2\pi}\le c_d^2\le\frac{d-1}{2\pi}.
\end{equation}
Indeed, $h(d-1)=(d-2)/(2h(d-2))\ge\sqrt{(d-2)/2}$.
Also, $c_d/\sqrt{d-1}$ increases strictly with $d$.

We call a finite sequence of positive numbers log-concave if the
ratio of each term to its predecessor is nonincreasing. Equivalently,
the square of each interior term is at least the product of its two
neighbors.

\pagebreak[3]

\begin{lemma}\label{lem:log-concave-sequences}
Let $0<\alpha<\pi/2$. Both sequences
\begin{equation}\label{eq:two-sequences}
 q_1(\alpha),\ldots,q_d(\alpha)
 \qquad\text{and}\qquad
 T_1(u),\ldots,T_{d-1}(u)
\end{equation}
are log-concave. Define $b_0=b_d=0$ and
\begin{equation}\label{eq:b-coefficients}
 b_i:=2h(i)h(d-i),\qquad 1\le i\le d-1.
\end{equation}
Then $b_i=b_{d-i}$, $b_0<b_1<\cdots<b_{\lfloor d/2\rfloor}$ and
\begin{equation}\label{eq:term-mass-relation}
 T_i(u)=\sqrt{uv}\,b_iq_i(\alpha),\qquad 0\le i\le d .
\end{equation}
\end{lemma}

\begin{proof}
For $1\le i\le d-1$, formulas \eqref{eq:interior-volumes} and
\eqref{eq:terms} give
\begin{align}
 q_i(\alpha)&=\frac{\Gamma(d/2)\,u^{(i-1)/2}v^{(d-i-1)/2}}
                   {2\Gamma((i+1)/2)\Gamma((d-i+1)/2)},
                   \label{eq:q-as-powers}\\
 T_i(u)&=\frac{\Gamma(d/2)\,u^{i/2}v^{(d-i)/2}}
                  {\Gamma(i/2)\Gamma((d-i)/2)}.
                  \label{eq:T-as-powers}
\end{align}
In each formula the logarithm of the numerator is affine in $i$
and the logarithm of the denominator is convex in $i$, by
log-convexity of the Gamma function. This proves log-concavity
for $1\le i\le d-1$.

It remains to include $q_d(\alpha)$ in the first sequence.
Substituting $x=\sin\beta$ in \eqref{eq:top-volume} gives
\begin{equation}\label{eq:last-mass-bound}
 q_d(\alpha)=c_d\int_0^{\sqrt u}\frac{x^{d-2}}{\sqrt{1-x^2}}\dd x
 \le \frac{c_d}{(d-1)\sqrt v}\,u^{(d-1)/2}.
\end{equation}
Here we used $1-x^2\ge v$ throughout the interval of integration.
Since $\Gamma((d+1)/2)=((d-1)/2)\Gamma((d-1)/2)$, the right-hand
side of \eqref{eq:last-mass-bound} is exactly the value obtained by
putting $i=d$ in the expression on the right of \eqref{eq:q-as-powers}.
With this value appended, log-concavity follows from the same
argument as before. Decreasing the last term to $q_d(\alpha)$
preserves the inequality $q_{d-1}(\alpha)^2\ge q_{d-2}(\alpha)q_d(\alpha)$.

Taking the ratio of \eqref{eq:T-as-powers} and \eqref{eq:q-as-powers}
gives \eqref{eq:term-mass-relation} for $1\le i\le d-1$. At $i=0,d$
both sides vanish. Finally, the function
$x\mapsto\log h(x)+\log h(d-x)$ on $(0,d)$ is strictly concave by
Lemma~\ref{lem:gamma-ratio} and symmetric about $d/2$. It is therefore
strictly increasing up to $d/2$, which proves the assertions about
the coefficients $b_i$.
\end{proof}

\begin{lemma}\label{lem:tail-bound}
For $0<\alpha<\pi/2$ and $1\le j\le d-2$ we have
\begin{equation}\label{eq:tail-bound}
 \frac{P_j(\alpha)}{T_{j+1}(u)}
 \le \frac{P_0(\alpha)}{T_1(u)}
 <\frac1{T_1(u)}.
\end{equation}
\end{lemma}

\begin{proof}
For fixed $\alpha$ abbreviate $q_i(\alpha)$ to $q_i$. Put
$r_i=q_{i+1}/q_i$ for $1\le i\le d-1$. By
Lemma~\ref{lem:log-concave-sequences}, $r_{j+a}\le r_a$ whenever
$1\le a\le d-j-1$. Thus, for $0\le\ell\le d-j-1$,
\[
 \frac{q_{j+1+\ell}}{q_{j+1}}
   =\prod_{a=1}^{\ell}r_{j+a}
   \le\prod_{a=1}^{\ell}r_a
   =\frac{q_{1+\ell}}{q_1},
\]
where the two empty products for $\ell=0$ equal one. Summation gives
\begin{equation}\label{eq:tail-first-mass}
 \frac{P_j(\alpha)}{q_{j+1}}
 \le \sum_{\ell=0}^{d-j-1}\frac{q_{1+\ell}}{q_1}
 \le \frac{P_0(\alpha)}{q_1}.
\end{equation}
By Lemma~\ref{lem:log-concave-sequences}, $b_{j+1}\ge b_1$.
Using \eqref{eq:term-mass-relation} and \eqref{eq:tail-first-mass}, we obtain
\[
 \frac{P_j(\alpha)}{T_{j+1}(u)}
 =\frac{1}{\sqrt{uv}\,b_{j+1}}\frac{P_j(\alpha)}{q_{j+1}}
 \le\frac{1}{\sqrt{uv}\,b_1}\frac{P_0(\alpha)}{q_1}
 =\frac{P_0(\alpha)}{T_1(u)}.
\]
Finally, $P_0(\alpha)=1-q_0(\alpha)<1$.
\end{proof}

\pagebreak[3]

\subsection{Monotonicity of \texorpdfstring{$F_j$ for $1\le j\le d-2$}%
{Fj for the interior indices}}\label{subsec:interior-indices}

We now differentiate \eqref{eq:sum-two-terms} with respect to $\alpha$.
Since $\mathrm du/\mathrm d\alpha=2\sqrt{uv}$, the chain rule gives
\begin{equation}\label{eq:angular-chain-rule}
 \sqrt{uv}\,\frac{\mathrm d}{\mathrm d\alpha}g(\sin^2\alpha)
    =2uv\,g'(u)
\end{equation}
for any differentiable function $g$ on $(0,1)$. This explains the
factor $\sqrt{uv}$ in the following lemma.

\begin{lemma}\label{lem:derivative-estimate}
Let $1\le j\le d-2$, $0<\alpha<\pi/2$ and put
$\eta(u):=e(u)-e(v)$. Then
\begin{align}
 \sqrt{uv}\,F_j'(\alpha)
  ={}&\bigl(j-du+\eta(u)\bigr)S_j(u)+T_{j+1}(u) \notag\\
     &+2uv\Bigl(e'(u)P_j(\alpha)
                -e'(v)\bigl(1-P_j(\alpha)\bigr)\Bigr).
                  \label{eq:threshold-derivative}
\end{align}
In particular,
\begin{equation}\label{eq:derivative-lower-bound}
 \sqrt{uv}\,F_j'(\alpha)>
 \bigl(j-du+\eta(u)\bigr)S_j(u)
       +\frac{du-1}{\nu(u)}T_{j+1}(u).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:term-derivative},
\[
 2uv\,S_j'(u)
 =(j-du)T_j(u)+(j+1-du)T_{j+1}(u)
 =(j-du)S_j(u)+T_{j+1}(u).
\]
In \eqref{eq:cap-combination}, differentiating the two weights
$P_j(\alpha)$ and $1-P_j(\alpha)$ contributes
$\eta(u)P_j'(\alpha)$ to the derivative with respect to $\alpha$.
After multiplication by $\sqrt{uv}$ this equals $\eta(u)S_j(u)$
by \eqref{eq:tail-derivative}. Since $v=1-u$, we have
$\mathrm dv/\mathrm d\alpha=-2\sqrt{uv}$. The derivatives of $e(u)$
and $e(v)$ therefore give the second line of
\eqref{eq:threshold-derivative}.

In the second line of \eqref{eq:threshold-derivative}, the term
involving $e'(v)$ is positive and the one involving $e'(u)$ is
negative. To bound the magnitude of the latter, use
\eqref{eq:cap-differential} and $e(u)>0$ to obtain
\[
 -e'(u)=\frac{T_1(u)}{u\nu(u)}
         -\frac{(d-2)e(u)}{\nu(u)}
       <\frac{T_1(u)}{u\nu(u)}.
\]
This is where we use the tail estimate \eqref{eq:tail-bound}. It gives
\begin{equation}\label{eq:negative-term}
 2uv\bigl(-e'(u)\bigr)P_j(\alpha)
   <\frac{2v}{\nu(u)}T_1(u)P_j(\alpha)
   <\frac{2v}{\nu(u)}T_{j+1}(u).
\end{equation}
Combining \eqref{eq:threshold-derivative} and \eqref{eq:negative-term},
and using $\nu(u)-2v=du-1$, proves \eqref{eq:derivative-lower-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:localization} for
$1\le j\le d-2$]
Suppose $0<u\le j/d$. We prove that $F_j'(\alpha)>0$.
In \eqref{eq:derivative-lower-bound} the coefficient $j-du$ is
nonnegative. The sign of $\eta(u)$ depends on whether $u$ lies
to the left or to the right of $1/2$.

\medskip
\noindent\textit{Case 1. $0<u\le1/2$.}
Here $\eta(u)\ge0$ by Lemma~\ref{lem:cap-integral}.
The coefficient $(du-1)/\nu(u)$ in \eqref{eq:derivative-lower-bound}
may be negative. We therefore collect both contributions to
$T_{j+1}(u)$ from the terms that do not involve $\eta(u)$. We obtain
\begin{align}
 (j-du)S_j(u)+\frac{du-1}{\nu(u)}T_{j+1}(u)
  ={}&(j-du)T_j(u) \notag\\
     &+\frac{j-1+(\nu(u)-1)(j-du)}{\nu(u)}T_{j+1}(u).
       \label{eq:collect-coefficients}
\end{align}
Both coefficients on the right are nonnegative, since $du\le j$,
$j\ge1$ and $\nu(u)\ge1$. The strict inequality in
\eqref{eq:derivative-lower-bound} now gives $F_j'(\alpha)>0$.

\pagebreak[3]

\medskip
\noindent\textit{Case 2. $1/2<u\le j/d$.}
Now $\eta(u)<0$. We show that the last term of
\eqref{eq:derivative-lower-bound} is large enough to compensate for
$\eta(u)S_j(u)$. First, since $v<1/2$ and $\nu(u)>d/2$,
\begin{equation}\label{eq:positive-coefficient}
 \frac{du-1}{\nu(u)}=1-\frac{2v}{\nu(u)}
     >1-\frac2d\ge\frac13 .
\end{equation}
Since $j-du\ge0$ and $\eta(u)>-e(v)$, it therefore suffices to prove
\begin{equation}\label{eq:opposite-cap-target}
 e(v)S_j(u)<\frac13 T_{j+1}(u).
\end{equation}

Proposition~\ref{prop:remainder-bound} gives
$e(v)<uT_1(v)/((3d-5)v)$. To use this estimate in
\eqref{eq:opposite-cap-target}, we compare $T_j(u)/T_{j+1}(u)$ with
$T_2(v)/T_1(v)$. By \eqref{eq:terms} and
Lemma~\ref{lem:log-concave-sequences},
\begin{equation}\label{eq:opposite-term-ratio}
 \frac{T_j(u)}{T_{j+1}(u)}
 =\frac{T_{d-j}(v)}{T_{d-j-1}(v)}
 \le\frac{T_2(v)}{T_1(v)} .
\end{equation}
Indeed, $d-j-1\ge1$, and the ratios of consecutive terms are
nonincreasing. It follows that
\begin{align}
 e(v)\frac{S_j(u)}{T_{j+1}(u)}
 &= e(v)\left(1+\frac{T_j(u)}{T_{j+1}(u)}\right) \notag\\
 &<\frac{u}{(3d-5)v}\bigl(T_1(v)+T_2(v)\bigr).
     \label{eq:opposite-product}
\end{align}

The assumptions $d/2<du\le j\le d-2$ imply $d\ge5$ and $v\ge2/d$.
With $\beta=\pi/2-\alpha$, we have $\sin^2\beta=v$. Applying
\eqref{eq:adjacent-terms} at $\beta$ with $i=2,3$ gives
\[
 T_1(v)+T_2(v)=u\bigl(q_2(\beta)+2q_3(\beta)\bigr)\le2u\le2.
\]
Also $u/v=1/v-1\le(d-2)/2$. The right-hand side of
\eqref{eq:opposite-product} is therefore at most
\[
 \frac{d-2}{3d-5}<\frac13.
\]
This proves \eqref{eq:opposite-cap-target}. Together with
\eqref{eq:positive-coefficient} and $j-du\ge0$, it proves positivity
of $F_j'(\alpha)$ in Case~2 as well.

We have established \eqref{eq:increasing-before} for every
$1\le j\le d-2$. Equation~\eqref{eq:derivative-reflection} gives
\eqref{eq:decreasing-after} for the same indices. The signs show
that neither an angle with $u\le j/d$ nor one with $u\ge(j+1)/d$
can maximize $F_j$. In particular, the derivatives at the two
angles corresponding to $j/d$ and $(j+1)/d$ are nonzero. This
proves \eqref{eq:maximizing-interval} for the interior indices.
\end{proof}

\subsection{The cases \texorpdfstring{$j=0$ and $j=d-1$}%
{j = 0 and j = d - 1}}\label{subsec:endpoint-indices}

By \eqref{eq:threshold-reflection}, it suffices to study $F_0$.
The sum of $(i-\mu(\alpha))q_i(\alpha)$ over $0\le i\le d$ is zero.
Omitting the term with $i=0$ therefore gives
\begin{equation}\label{eq:first-function}
 F_0(\alpha)=\mu(\alpha)q_0(\alpha).
\end{equation}
As $\alpha$ increases, the first factor increases and the second
decreases. We will show that for $1/d\le u<1$ the relative rate of
decrease of $q_0(\alpha)$ exceeds the relative rate of increase of
$\mu(\alpha)$.

\begin{proof}[Proof of Theorem~\ref{thm:localization} for
$j=0$ and $j=d-1$]
Suppose first that $1/d\le u<1$. Recall from \eqref{eq:mean-u} that
$\mu(\alpha)=\widehat\mu(u)$. By \eqref{eq:bottom-volume} and
\eqref{eq:cap-and-first-term},
\[
 \sqrt{uv}\,q_0'(\alpha)
   =-c_d\sqrt u\,v^{(d-1)/2}=-T_1(u).
\]
Both factors in \eqref{eq:first-function} are positive. Logarithmic
differentiation and \eqref{eq:angular-chain-rule} give
\begin{equation}\label{eq:first-log-derivative}
 \sqrt{uv}\,\frac{F_0'(\alpha)}{F_0(\alpha)}
   =\frac{2uv\,\widehat\mu'(u)}{\widehat\mu(u)}
      -\frac{T_1(u)}{q_0(\alpha)}.
\end{equation}
We will compare the two terms on the right with the same quantity,
$\nu(u)-1/2$.

\pagebreak[3]

\medskip
\noindent\textit{An upper bound for the first term.}
Put $x=\min\{u,v\}$ so that $0<x\le1/2$. By \eqref{eq:reflection},
$\widehat\mu(1-u)=d-\widehat\mu(u)$, hence
$\widehat\mu'(u)=\widehat\mu'(x)$. By
Proposition~\ref{prop:mean-bounds}, $\widehat\mu$ is concave on
$[0,1/2]$. The tangent line at $x$ lies above the graph at $0$,
so
\begin{equation}\label{eq:tangent-at-smaller}
 x\widehat\mu'(u)=x\widehat\mu'(x)
 \le\widehat\mu(x)-\widehat\mu(0)=\widehat\mu(x)-\tfrac12 .
\end{equation}
Since $u\ge1/d$ and $d\ge3$, we have
\[
 \nu(u)-2v=du-1\ge0,\qquad
 \nu(u)-2u=1-u+(d-3)u\ge0 .
\]
Thus $2uv=2x\max\{u,v\}\le x\nu(u)$. Also
$\widehat\mu(x)\le\widehat\mu(u)$ by monotonicity and
$\widehat\mu(x)\le\nu(x)\le\nu(u)$ by \eqref{eq:mean-bounds}.
Combining these inequalities with \eqref{eq:tangent-at-smaller}
and using $\widehat\mu'(u)>0$ from \eqref{eq:mean-slope}, we obtain
\begin{equation}\label{eq:first-mean-rate}
 \frac{2uv\,\widehat\mu'(u)}{\widehat\mu(u)}
 \le \nu(u)\frac{\widehat\mu(x)-1/2}{\widehat\mu(u)}
 \le \nu(u)\left(1-\frac{1}{2\widehat\mu(x)}\right)
 \le \nu(u)-\frac12 .
\end{equation}

\medskip
\noindent\textit{A lower bound for the second term.}
By \eqref{eq:cap-function} we have
$\nu(u)q_0(\alpha)=T_1(u)+e(u)$. Thus
\begin{equation}\label{eq:first-cap-rate}
 \frac{T_1(u)}{q_0(\alpha)}>\nu(u)-\frac12
 \quad\Longleftrightarrow\quad
 \bigl(2\nu(u)-1\bigr)e(u)<T_1(u).
\end{equation}
To verify the inequality on the right, recall from \eqref{eq:cap-bound}
that $e(u)<(1-u)T_1(u)/((3d-5)u)$. The desired conclusion follows
since $u\ge1/d$ implies
\[
 (3d-5)u-(1-u)\bigl(2\nu(u)-1\bigr)
    =du-1+2(d-2)u^2>0 .
\]
By \eqref{eq:first-mean-rate} and \eqref{eq:first-cap-rate}, the
right-hand side of \eqref{eq:first-log-derivative} is strictly negative.
This proves \eqref{eq:decreasing-after} for $j=0$.

\medskip
\noindent\textit{Excluding the angle zero.}
For $j=0$ the range in \eqref{eq:increasing-before} is empty, so
we still need to exclude $\alpha=0$ as a maximizer. From
\eqref{eq:interior-volumes}--\eqref{eq:bottom-volume} we obtain
\[
 q_0'(0+)=-c_d,\qquad q_2'(0+)=c_d,\qquad
 q_i'(0+)=0\quad(i\notin\{0,2\}).
\]
Indeed, $q_2(\alpha)=c_d\sin\alpha\cos^{d-3}\alpha$, while
$q_1(\alpha)=\tfrac12\cos^{d-2}\alpha$ and each $q_i(\alpha)$
with $i\ge3$ is $O(\alpha^2)$ as $\alpha\downarrow0$. It follows
that $\mu'(0+)=2c_d$. Since $\mu(0)=q_0(0)=1/2$, we conclude that
\[
 F_0'(0+)=2c_d\cdot\frac12-\frac12 c_d=\frac{c_d}{2}>0 .
\]
Consequently every maximizing angle of $F_0$ satisfies $0<u<1/d$.
The identity $F_{d-1}(\alpha)=F_0(\pi/2-\alpha)$ gives both the
derivative assertion and the location of the maximizing angles for
$j=d-1$. This completes the proof of Theorem~\ref{thm:localization}.
\end{proof}

For $1\le j<k=\lfloor(d-1)/2\rfloor$, every angle attaining $B_j$
satisfies $j/d<u<(j+1)/d\le k/d<1/2$ by \eqref{eq:maximizing-interval}.
In Section~\ref{sec:comparison} we can therefore use
\eqref{eq:relative-remainder} at $u$ and compare $F_j(\alpha)$ with
$F_{j+1}(\alpha_*)$ at the angle defined in \eqref{eq:reflected-argument}.


\section{Comparison of the maxima of the functions
\texorpdfstring{$F_j$}{Fj}}\label{sec:comparison}

\subsection{The comparison theorem and the proof of
Theorem~\texorpdfstring{\ref{thm:ordered-maxima}}{2.1}}\label{subsec:pointwise-comparison}

Throughout this section, $d\ge3$ and $k=\lfloor(d-1)/2\rfloor$.
Recall from \eqref{eq:individual-maxima} and \eqref{eq:sum-two-terms}
that, for $u=\sin^2\alpha$,
\[
 B_j=\max_{0\le\alpha\le\pi/2}F_j(\alpha),\qquad
 F_j(\alpha)=S_j(u)+R_j(u),\qquad S_j(u)=T_j(u)+T_{j+1}(u).
\]
By Theorem~\ref{thm:localization}, every angle attaining $B_j$ satisfies
$j/d<u<(j+1)/d$. To compare $B_j$ with $B_{j+1}$, we reflect this
interval about its right endpoint. The reflection acts on $u$.
The corresponding angles are obtained by taking the inverse of
$\alpha\mapsto\sin^2\alpha$ on $[0,\pi/2]$.

\begin{theorem}\label{thm:pointwise-comparison}
Let $d\ge3$ and $k=\lfloor(d-1)/2\rfloor$. For any integer
$0\le j<k$ and any \mbox{$u\in[j/d,(j+1)/d]$}, put
\[
 u_*=\frac{2(j+1)}d-u,\qquad
 \alpha=\arcsin\sqrt u,\qquad \alpha_*=\arcsin\sqrt{u_*}.
\]
Then $(j+1)/d\le u_*\le(j+2)/d$ and
\begin{equation}\label{eq:reflected-comparison}
 F_j(\alpha)<T_{j+1}(u_*)+T_{j+2}(u_*)<F_{j+1}(\alpha_*).
\end{equation}
\end{theorem}

The second inequality follows from \eqref{eq:tail-cap} and
\eqref{eq:remainder-positive}, since $0<u_*<1$. The first inequality
says that the two terms of $S_{j+1}(u_*)$ alone exceed the entire
sum $S_j(u)+R_j(u)$. Figure~\ref{fig:reflected-functions} shows both
inequalities for one pair of consecutive indices.

\begin{figure}[htbp]
 \centering
 \ReflectedFunctions
 \caption{Comparison \eqref{eq:reflected-comparison} for $d=7$ and
 $j=2$. At each horizontal position, read $u$ on the lower axis and
 $u_*=6/7-u$ on the upper axis. The vertical gap between the upper
 two curves is $R_3(u_*)$.}
 \label{fig:reflected-functions}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:ordered-maxima} assuming
Theorem~\ref{thm:pointwise-comparison}]
Fix $0\le j<k$ and choose $\alpha$ with $F_j(\alpha)=B_j$.
By \eqref{eq:maximizing-interval}, $u=\sin^2\alpha$ belongs to the
interval in Theorem~\ref{thm:pointwise-comparison}. Thus
\[
 B_j=F_j(\alpha)<S_{j+1}(u_*)<F_{j+1}(\alpha_*)\le B_{j+1}.
\]
The last inequality follows from \eqref{eq:individual-maxima} even
if $\alpha_*$ does not maximize $F_{j+1}$. The symmetry
$B_j=B_{d-1-j}$ follows from \eqref{eq:threshold-reflection}.
\end{proof}

\medskip
\noindent\textit{Interlacing of the maxima.}
Put $\widetilde B_j=\max_{0\le u\le1}S_j(u)$. The proof just given
yields $B_j<\widetilde B_{j+1}$ for $j<k$. Also, $S_j$ vanishes at
both endpoints and is positive in the interior. At any maximizer of
$S_j$, the remainder $R_j$ is therefore positive by
\eqref{eq:remainder-positive}. Hence $\widetilde B_j<B_j$, and so
\[
 \widetilde B_0<B_0<\widetilde B_1<B_1<\cdots<
 \widetilde B_k<B_k .
\]

\pagebreak[3]

\subsection{The effect of reflection on the functions
\texorpdfstring{$T_i$}{Ti}}\label{subsec:two-ratios}

The sums $S_j(u)$ and $S_{j+1}(u_*)$ have one function in common,
namely $T_{j+1}$. Its maximum is at $(j+1)/d$ by
\eqref{eq:term-derivative}. The arguments $u$ and $u_*$ are equally
far from this point. We first show that the value on the right is
at least as large as the value on the left. We then compare the
other two terms, $T_j(u)$ and $T_{j+2}(u_*)$.

\begin{lemma}\label{lem:reflected-terms}
Under the assumptions of Theorem~\ref{thm:pointwise-comparison},
\begin{equation}\label{eq:common-term}
 T_{j+1}(u_*)\ge T_{j+1}(u),
\end{equation}
with equality precisely when $u=(j+1)/d$. If $1\le j<k$, then
\begin{equation}\label{eq:other-terms}
 T_{j+2}(u_*)\ge\lambda_{d,j}T_j(u),\qquad
 \lambda_{d,j}:=\frac{A(j)}{A(d-j-2)}>1,
\end{equation}
where $A(x):=(1+2/x)^{(x+2)/2}$ for $x>0$.
\end{lemma}

\begin{proof}
Put $a=j+1$ and $b=d-j-1$. Since $a\le k<d/2$, we have $a<b$.
Use $t=a-du$ to measure the distance from the point of reflection
in units of $1/d$. Thus $0\le t\le1$ and
\[
 u=\frac{a-t}{d},\quad u_*=\frac{a+t}{d},\qquad
 1-u=\frac{b+t}{d},\quad 1-u_*=\frac{b-t}{d}.
\]
In the following derivatives $u$ and $u_*$ are functions of $t$.
For $0<t<1$ put
\[
 Q(t):=\frac1{a^2-t^2}-\frac1{b^2-t^2}>0 .
\]
We claim that
\begin{align}
 \frac{\mathrm d}{\mathrm dt}\log\frac{T_a(u_*)}{T_a(u)}
     &=t^2Q(t),\label{eq:common-ratio-derivative}\\
 \frac{\mathrm d}{\mathrm dt}\log\frac{T_{a+1}(u_*)}{T_{a-1}(u)}
     &=-t(1-t)Q(t)\qquad (j\ge1).
          \label{eq:other-ratio-derivative}
\end{align}

To compute both derivatives, take $r=0$ in the first case and $r=1$
in the second. Recall from \eqref{eq:terms} that
\[
 T_i(x)=\frac{\Gamma(d/2)}{\Gamma(i/2)\Gamma((d-i)/2)}
        x^{i/2}(1-x)^{(d-i)/2},\qquad 1\le i\le d-1.
\]
Substituting the four expressions for $u,u_*,1-u,1-u_*$ shows that
$T_{a+r}(u_*)/T_{a-r}(u)$ is a constant independent of $t$ times
\[
 \frac{(a+t)^{(a+r)/2}(b-t)^{(b-r)/2}}
      {(a-t)^{(a-r)/2}(b+t)^{(b+r)/2}} .
\]
Taking the logarithmic derivative, we collect the terms involving
$a$ and those involving $b$ separately. This gives
\begin{align*}
 \frac{\mathrm d}{\mathrm dt}\log\frac{T_{a+r}(u_*)}{T_{a-r}(u)}
 &=\frac12\left(\frac{a+r}{a+t}+\frac{a-r}{a-t}\right)
   -\frac12\left(\frac{b-r}{b-t}+\frac{b+r}{b+t}\right)\\
 &=\frac{a^2-rt}{a^2-t^2}-\frac{b^2-rt}{b^2-t^2}\\
 &=(t^2-rt)Q(t).
\end{align*}
In the last step we subtracted one from each fraction.
This proves \eqref{eq:common-ratio-derivative} and
\eqref{eq:other-ratio-derivative}.

At $t=0$ the ratio in \eqref{eq:common-ratio-derivative} is one.
It increases strictly for $0<t<1$. This gives \eqref{eq:common-term}
and its equality case, including $t=1$ by continuity when $a>1$.
If $a=1$ and $t=1$, then $T_1(0)=0<T_1(2/d)$.

\pagebreak[3]

Now suppose $j\ge1$. The ratio in \eqref{eq:other-ratio-derivative}
decreases strictly and takes its minimum at $t=1$. At this point
$u=j/d$ and $u_*=(j+2)/d$, so both terms are evaluated at their
respective maxima. Put $\ell=d-j-2$. In the ratio of the two
coefficients in \eqref{eq:terms}, the recurrence for the Gamma
function gives
\[
 \frac{\Gamma(j/2)\Gamma((\ell+2)/2)}
      {\Gamma((j+2)/2)\Gamma(\ell/2)}=\frac{\ell}{j}.
\]
The factor $d^{-d/2}$ occurs in both terms and cancels. We obtain
\begin{align*}
 \frac{T_{j+2}((j+2)/d)}{T_j(j/d)}
 &=\frac{\ell}{j}\,
   \frac{(j+2)^{(j+2)/2}\ell^{\ell/2}}
        {j^{j/2}(\ell+2)^{(\ell+2)/2}}
 =\frac{A(j)}{A(\ell)} .
\end{align*}
Finally, $d\ge2j+3$ gives $\ell\ge j+1$. The function $A$ is strictly
decreasing, since for $x>0$,
\[
 -\frac{\mathrm d}{\mathrm dx}\log A(x)
   =\frac1x-\frac12\log(1+2/x)>0
\]
by $\log(1+y)<y$ for $y>0$. Thus $A(j)/A(\ell)>1$, completing the
proof of \eqref{eq:other-terms}.
\end{proof}

For $1\le j<k$, the two bounds in Lemma~\ref{lem:reflected-terms}
give
\begin{align*}
 S_{j+1}(u_*)-F_j(\alpha)
   &=\bigl(T_{j+1}(u_*)-T_{j+1}(u)\bigr)
     +\bigl(T_{j+2}(u_*)-T_j(u)\bigr)-R_j(u)\\
   &\ge(\lambda_{d,j}-1)T_j(u)-R_j(u).
\end{align*}
Thus we need an upper bound on $R_j(u)$ relative to $T_j(u)$.
For $j=0$ we have $T_0(u)=0$ and must estimate $R_0(u)$ directly.
We do this in Subsection~\ref{subsec:first-comparison}.

\subsection{An estimate for the remainder \texorpdfstring{$R_j(u)$
when $1\le j<k$}{Rj(u) when 1 <= j < k}}\label{subsec:positive-remainder}

\begin{lemma}\label{lem:relative-gain}
For $1\le j<k$ and $j/d\le u\le(j+1)/d$, we have
\begin{equation}\label{eq:remainder-vs-gain}
 \frac{R_j(u)}{T_j(u)}<\lambda_{d,j}-1 .
\end{equation}
\end{lemma}

\begin{proof}
Here $d\ge2j+3$ and $0<u\le k/d<1/2$. In particular, we can
use \eqref{eq:relative-remainder}. We first give a lower bound for
the right-hand side of \eqref{eq:remainder-vs-gain}.

\medskip
\noindent\textit{A lower bound for $\lambda_{d,j}-1$.}
Since $d-j-2\ge j+1$ and $A$ is decreasing,
$\lambda_{d,j}\ge A(j)/A(j+1)$. For $x>0$ we have
\[
 -\frac{\mathrm d}{\mathrm dx}\log A(x)
 =\frac1x-\frac12\log(1+2/x)
 =\frac12\int_0^2\frac{s}{x(x+s)}\dd s
 >\frac1{x(x+2)} .
\]
Indeed, $s/(x(x+s))=1/x-1/(x+s)$, and replacing $x+s$ in the
denominator by $x+2$ decreases the integral. Since $y-1\ge\log y$
for $y>0$, it follows that
\begin{equation}\label{eq:gain-lower}
 \lambda_{d,j}-1\ge\log\frac{A(j)}{A(j+1)}
 >\int_j^{j+1}\frac{\dd x}{x(x+2)}
 >\frac1{(j+1)(j+3)} .
\end{equation}

\medskip
\noindent\textit{The case $j\ge3$.}
For $j\ge2$, we have $3(d-j)\le3d-5$, so \eqref{eq:relative-remainder}
gives
\[
 \frac{R_j(u)}{T_j(u)}<\frac1{3j}\frac{T_1(u)}{T_j(u)}.
\]
In view of \eqref{eq:gain-lower}, we seek a bound of order $1/j^2$.
The second factor $1/j$ will follow from $T_j(u)\ge T_3(u)\ge jT_1(u)$. We first compare the
two neighbors of $T_j(u)$. By \eqref{eq:adjacent-terms} with $i=j$,
\[
 \frac{T_{j+1}(u)}{T_{j-1}(u)}
 =\frac{d-j-1}{j-1}\frac{u}{1-u}
 \ge\frac{(d-j-1)j}{(j-1)(d-j)}>1 .
\]
The first inequality uses $u\ge j/d$. For the second, the numerator
exceeds the denominator by $d-2j>0$.

\pagebreak[3]

By the log-concavity in
Lemma~\ref{lem:log-concave-sequences},
\[
 T_j(u)^2\ge T_{j-1}(u)T_{j+1}(u)>T_{j-1}(u)^2 .
\]
Hence $T_j(u)/T_{j-1}(u)>1$. All earlier ratios of consecutive terms
are at least as large. In particular $T_j(u)\ge T_3(u)$, and
\eqref{eq:adjacent-terms} with $i=2$ gives
\[
 \frac{T_j(u)}{T_1(u)}
 \ge\frac{T_3(u)}{T_1(u)}
 =(d-3)\frac{u}{1-u}
 \ge\frac{(d-3)j}{d-j}\ge j .
\]
Consequently,
\[
 \frac{R_j(u)}{T_j(u)}
 <\frac1{3j^2}<\frac1{(j+1)(j+3)}<\lambda_{d,j}-1 .
\]
Here $3j^2-(j+1)(j+3)=2j(j-2)-3>0$ for $j\ge3$, and we used
\eqref{eq:gain-lower} in the last step.

\medskip
\noindent\textit{The case $j=2$.}
For $j=2$ and $j=1$ we use $A(j)/A(j+1)$ directly, since the
last bound in \eqref{eq:gain-lower} loses too much in these cases.
When $j=2$, we have $d\ge7$ and $u\ge2/d$. By \eqref{eq:terms},
\eqref{eq:cap-and-first-term} and \eqref{eq:cap-constant-bounds},
\[
 \frac{T_2(u)}{T_1(u)}
 =\frac{d-2}{2c_d}\sqrt{\frac{u}{1-u}}
 \ge\sqrt{\frac{\pi(d-2)}{d-1}}
 \ge\sqrt{\frac{5\pi}{6}}>\frac32 .
\]
Applying \eqref{eq:relative-remainder} at $j=2$ yields
\[
 \frac{R_2(u)}{T_2(u)}
 <\frac16\frac{T_1(u)}{T_2(u)}
 <\frac19
 <\frac4{(5/3)^{5/2}}-1
 =\frac{A(2)}{A(3)}-1
 \le\lambda_{d,2}-1 .
\]
Indeed, squaring both sides of $4/(5/3)^{5/2}>10/9$ and clearing
denominators gives the equivalent inequality
$16\cdot3^9=314\,928>312\,500=100\cdot5^5$.

\medskip
\noindent\textit{The case $j=1$.}
Now $d\ge5$ and $1/d\le u\le2/d$. Here the factor
$T_1(u)/T_j(u)$ in \eqref{eq:relative-remainder} equals one.
Write $v=1-u$ and $q_i=q_i(\alpha)$. For a sharper estimate, we
retain part of the weight of $e(v)$ in \eqref{eq:cap-combination}. Since $u<v$, we have
$e(v)<e(u)$ by Lemma~\ref{lem:cap-integral}. Thus
\begin{align*}
 R_1(u)&=(1-q_0-q_1)e(u)+(q_0+q_1)e(v)\\
       &\le (1-q_1)e(u)+q_1 e(v).
\end{align*}
By \eqref{eq:cap-and-first-term},
$T_1(v)/T_1(u)=(u/v)^{(d-2)/2}$. Applying \eqref{eq:cap-bound}
at both $u$ and $v$ gives
\[
 (3d-5)\frac{R_1(u)}{T_1(u)}
 <\frac vu(1-q_1)+q_1\left(\frac uv\right)^{d/2}.
\]
By \eqref{eq:interior-volumes}, $q_1=v^{(d-2)/2}/2$. Bernoulli's
inequality gives $v^{(d-2)/2}\ge1-(d-2)u/2$, since $(d-2)/2\ge1$.
Thus
\[
 1-q_1\le\frac12+\frac{d-2}{4}u,\qquad
 q_1\left(\frac uv\right)^{d/2}
 =\frac{u^{d/2}}{2v}\le\frac u2 .
\]
Here $d\ge5$ gives $u^{d/2-1}\le u\le v$.
Using $v/u\le d-1$ and $(d-2)/4\ge1/2$, we obtain
\[
 (3d-5)\frac{R_1(u)}{T_1(u)}
 <\frac{d-1}{2}+\frac{d-2}{4}v+\frac u2
 \le\frac{d-1}{2}+\frac{d-2}{4}=\frac{3d-4}{4}.
\]
It follows that
\[
 \frac{R_1(u)}{T_1(u)}
 <\frac14+\frac{1}{4(3d-5)}
 \le\frac{11}{40}<\frac{3\sqrt3}{4}-1
 =\frac{A(1)}{A(2)}-1\le\lambda_{d,1}-1 .
\]
Indeed, $11/40<3\sqrt3/4-1$ is equivalent to $17<10\sqrt3$.
This completes the proof of \eqref{eq:remainder-vs-gain}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pointwise-comparison} for $1\le j<k$]
By \eqref{eq:other-terms} and \eqref{eq:remainder-vs-gain},
$T_{j+2}(u_*)\ge\lambda_{d,j}T_j(u)>T_j(u)+R_j(u)$.
Adding \eqref{eq:common-term} gives $S_{j+1}(u_*)>F_j(\alpha)$.
The second inequality in \eqref{eq:reflected-comparison} follows
from \eqref{eq:remainder-positive}.
\end{proof}

\pagebreak[3]

\subsection{The comparison of \texorpdfstring{$F_0$ and $F_1$}{F0 and F1}}
\label{subsec:first-comparison}

For $0\le u\le1/d$ put $u_*=2/d-u$. Since $T_0=0$, we need to show
\[
 T_1(u)+R_0(u)<T_1(u_*)+T_2(u_*).
\]
By \eqref{eq:common-term}, $T_1(u_*)\ge T_1(u)$. We shall compare
$R_0(u)$ directly with $T_2(u_*)$ for $d\ge4$.

\begin{lemma}\label{lem:first-remainder}
For $d\ge3$ and $0\le u\le1$, we have
\begin{equation}\label{eq:first-remainder}
 R_0(u)\le\frac{1-u}{4}.
\end{equation}
The inequality is strict for $0<u<1$.
\end{lemma}

\begin{proof}
Put $v=1-u$ and $q_i=q_i(\alpha)$, where $\alpha=\arcsin\sqrt u$.
For $0<u<1$ the factor $1-u/x^2$ in \eqref{eq:cap-integral} is
strictly less than $1-u$ for $\sqrt u\le x<1$. Comparing the
integrals in \eqref{eq:cap-integral} and \eqref{eq:cap-and-first-term}
therefore gives $e(u)<v q_0$. Replacing $u$ by $v$ gives $e(v)<u q_d$.
Since $P_0(\alpha)=1-q_0$ and $q_d\le1-q_0$, it follows from
\eqref{eq:cap-combination} that
\[
 R_0(u)=e(u)(1-q_0)+e(v)q_0
 <v q_0(1-q_0)+u q_d q_0
 \le q_0(1-q_0).
\]

To estimate this product, recall from \eqref{eq:cap-and-first-term}
that $q_0$ is the integral of $c_d(1-x^2)^{(d-3)/2}$ over
$[\sqrt u,1]$. This integrand is nonincreasing, so its average
on $[\sqrt u,1]$ is at most its average on $[0,1]$. The latter
equals $1/2$ by \eqref{eq:cap-and-first-term} at $\alpha=0$. Hence
\[
 \frac{q_0}{1-\sqrt u}\le
 c_d\int_0^1(1-x^2)^{(d-3)/2}\dd x=\frac12 .
\]
Thus $1/2-q_0\ge\sqrt u/2$, and
\[
 q_0(1-q_0)=\frac14-\left(\frac12-q_0\right)^2
 \le\frac{1-u}{4}.
\]
This proves strictness for $0<u<1$. By \eqref{eq:cap-combination},
$R_0(0)=1/4$ and $R_0(1)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pointwise-comparison} for $j=0$]
\textit{The case $d\ge4$.}
We claim that
\begin{equation}\label{eq:reflected-second}
 T_2(2/d-u)\ge\frac{1-u}{4},\qquad 0\le u\le1/d.
\end{equation}
Put $x=2/d-u$, so $1-u=1-2/d+x$. By \eqref{eq:terms} it suffices to
show that
\[
 g(x):=\frac{T_2(x)}{1-2/d+x}
 =\frac{d-2}{2}\frac{x}{1-2/d+x}(1-x)^{(d-2)/2}
 \ge\frac14,\qquad 1/d\le x\le2/d .
\]
The function $\log g$ is concave. Indeed,
\[
 (\log g)''(x)
 =-\frac1{x^2}+\frac1{(1-2/d+x)^2}-\frac{d-2}{2(1-x)^2}<0 .
\]
Thus $\log g$ lies above the chord joining its endpoint values,
so it is enough to check the two endpoints.

At $x=1/d$, Bernoulli's inequality with exponent $(d-2)/2\ge1$
gives
\[
 g(1/d)=\frac{d-2}{2(d-1)}\left(1-\frac1d\right)^{(d-2)/2}
 \ge\frac{d-2}{2(d-1)}\left(1-\frac{d-2}{2d}\right)
 =\frac{d^2-4}{4d(d-1)}\ge\frac14 .
\]
At $x=2/d$ we have $g(2/d)=(1-2/d)^{d/2}$. The function
$s\mapsto\log(1-s)$ is concave on $[0,1/2]$. Comparing it with
its chord on this interval gives $\log(1-s)\ge-2s\log 2$. Taking $s=2/d$ gives
$\log g(2/d)\ge-2\log 2$, so $g(2/d)\ge1/4$. This proves
\eqref{eq:reflected-second}.

For $0<u\le1/d$, the strict inequality in Lemma~\ref{lem:first-remainder}
and \eqref{eq:reflected-second} give $R_0(u)<T_2(u_*)$.
Together with \eqref{eq:common-term}, this yields
$F_0(\alpha)<S_1(u_*)$. At $u=0$ we have $R_0(0)\le T_2(2/d)$,
and $T_1(0)=0<T_1(2/d)$ gives strictness for the sum.

\pagebreak[3]

\medskip
\noindent\textit{The case $d=3$.}
Here \eqref{eq:reflected-second} fails at $u=0$, since
$T_2(2/3)=1/(3\sqrt3)<1/4$. We compare the sums directly.
Write $x=\sqrt u$ and $y=\sqrt{1-u}$. From
\eqref{eq:interior-volumes}--\eqref{eq:bottom-volume} we obtain
\[
 (q_0(\alpha),q_1(\alpha),q_2(\alpha),q_3(\alpha))
 =\tfrac12(1-x,y,x,1-y),\qquad
 \mu(\alpha)=\tfrac32+x-y .
\]
By \eqref{eq:first-function} and $y=\sqrt{1-x^2}\ge1-x^2$,
\begin{align*}
 F_0(\alpha)
 &=\frac{1-x}{2}\left(\frac32+x-y\right)
 \le\frac{1-x}{2}\left(\frac12+x+x^2\right)\\
 &=\frac14+\frac x4-\frac{x^3}{2}
 \le\frac14+\frac1{6\sqrt6}.
\end{align*}
For the last inequality, the derivative $1/4-3x^2/2$ changes sign
from positive to negative at $x=1/\sqrt6$.

Since $1/3\le u_*\le2/3$, we have
$u_*(1-u_*)=1/4-(u_*-1/2)^2\ge2/9$. Put $z=\sqrt{u_*(1-u_*)}$.
By \eqref{eq:terms} and $z\ge\sqrt2/3$,
\[
 S_1(u_*)=\frac z2\bigl(\sqrt{1-u_*}+\sqrt{u_*}\bigr)
 =\frac z2\sqrt{1+2z}
 \ge\frac{2+\sqrt2}{6\sqrt3}>\frac14+\frac1{6\sqrt6}.
\]
To see the last inequality, multiply by $12\sqrt6$ and subtract
$2$ from both sides. The resulting inequality
$2+4\sqrt2>3\sqrt6$ follows by squaring, since
$36+16\sqrt2>54$. We have proved $F_0(\alpha)<S_1(u_*)$ also
for $d=3$.

Since $0<u_*<1$, \eqref{eq:remainder-positive} gives
$S_1(u_*)<F_1(\alpha_*)$ in all dimensions $d\ge3$.
This proves \eqref{eq:reflected-comparison} for $j=0$ and completes
the proof of Theorem~\ref{thm:pointwise-comparison}.
\end{proof}

\medskip
\noindent\textit{Reduction to a single function on a single interval.}
By \eqref{eq:envelope} and \eqref{eq:exchange-maxima}, an angle
maximizes $M_d$ precisely when some $F_j$ attains the largest of the
numbers $B_0,\ldots,B_{d-1}$ there. By Theorem~\ref{thm:ordered-maxima},
the only such index for $d=2m+1$ is $k=m$. In this case $F_k$ is
symmetric about $\pi/4$ by \eqref{eq:threshold-reflection}.
For $d=2m$ the two indices are $k=m-1$ and $k+1=m$. By
\eqref{eq:maximizing-interval}, every maximizing angle of $F_k$ is
less than $\pi/4$ and every maximizing angle of $F_{k+1}$ is greater
than $\pi/4$. The reflection $\alpha\mapsto\pi/2-\alpha$ interchanges
these two sets of angles.

In both cases we may therefore restrict attention to $F_k$ on
$[0,\pi/4]$. By \eqref{eq:maximizing-interval}, every maximizing
angle of $F_k$ satisfies $\sin^2\alpha>k/d$. Consequently,
\begin{equation}\label{eq:central-reduction}
 \max_{0\le\alpha\le\pi/2}M_d(\alpha)
 =2\max_{\arcsin\sqrt{k/d}\le\alpha\le\pi/4}F_k(\alpha).
\end{equation}
The maximizing angles on the left are precisely those on the right
together with their reflections about $\pi/4$. In
Section~\ref{sec:classification} we prove that $F_k$ is
strictly concave in $\alpha$ on the interval in \eqref{eq:central-reduction}.


\section{Strict concavity and the characterization of the maximizing cones}
\label{sec:classification}

\subsection{Strict concavity and uniqueness of the maximizing angles}
\label{subsec:unique-angles}

Throughout this section we assume $d\ge3$ and put $k=\lfloor(d-1)/2\rfloor$. By
\eqref{eq:central-reduction},
\[
 \max_{0\le\alpha\le\pi/2}M_d(\alpha)
   =2\max_{\arcsin\sqrt{k/d}\le\alpha\le\pi/4}F_k(\alpha).
\]
To prove uniqueness of the maximizing angle on the right, it suffices
to establish strict concavity of $F_k$ on the indicated interval.
We shall prove a corresponding result for every index $j$.

Recall from \eqref{eq:threshold-sum} and \eqref{eq:individual-maxima} that
\[
 F_j(\alpha)=\sum_{i=j+1}^{d}\bigl(i-\mu(\alpha)\bigr)q_i(\alpha),
 \qquad B_j=\max_{0\le\alpha\le\pi/2}F_j(\alpha).
\]
Here $q_i(\alpha)=\PP\{V_{\K}=i\}$ and $\mu(\alpha)=\E V_{\K}$.
For $j=0,\ldots,d-1$, let
\[
 I_j:=\left[\arcsin\sqrt{j/d},\,\arcsin\sqrt{(j+1)/d}\right].
\]
Theorem~\ref{thm:localization} gives the sign of $F_j'$ on either
side of $I_j$. We now show that $F_j'$ decreases strictly within
$I_j$. The derivatives in the following theorem are taken with
respect to the half-opening angle $\alpha$.

\begin{theorem}\label{thm:strict-concavity}
Let $d\ge3$ and $j\in\{0,\ldots,d-1\}$. Then
\begin{equation}\label{eq:strict-concavity}
 F_j''(\alpha)<0\qquad\text{for every }\alpha\in\operatorname{int}I_j .
\end{equation}
In particular, $F_j$ is strictly concave on $I_j$.

The equation $F_j'(\alpha)=0$ has exactly one solution in
$(0,\pi/2)$. This solution, denoted by $\beta_j$, belongs to
$\operatorname{int}I_j$ and satisfies
\begin{equation}\label{eq:sign-at-peak}
 \begin{aligned}
 F_j'(\alpha)&>0 &&\text{for }0<\alpha<\beta_j,\\
 F_j'(\alpha)&<0 &&\text{for }\beta_j<\alpha<\pi/2 .
 \end{aligned}
\end{equation}
Consequently, $B_j=F_j(\beta_j)$, and $\beta_j$ is the unique
maximizer of $F_j$ on $[0,\pi/2]$.
\end{theorem}

\begin{proof}[Deduction of the remaining assertions from
\eqref{eq:strict-concavity}]
The function $F_j$ is continuous on $[0,\pi/2]$ and smooth on
$(0,\pi/2)$. It attains its maximum, and every maximizing angle
belongs to $\operatorname{int}I_j$ by \eqref{eq:maximizing-interval}.
At any such angle $F_j'$ vanishes. By \eqref{eq:strict-concavity},
$F_j'$ is strictly decreasing on $\operatorname{int}I_j$. Hence
$F_j$ is strictly concave on $I_j$ and $F_j'$ vanishes at just one
point $\beta_j$ in its interior. This proves \eqref{eq:sign-at-peak}
there. Equations \eqref{eq:increasing-before} and
\eqref{eq:decreasing-after} give the stated signs at all remaining
points of $(0,\pi/2)$.
\end{proof}

The interiors of the intervals $I_j$ are disjoint and ordered from
left to right. Thus
\begin{equation}\label{eq:ordered-angles}
 0<\beta_0<\beta_1<\cdots<\beta_{d-1}<\pi/2 .
\end{equation}
Moreover, \eqref{eq:threshold-reflection} shows that
$\pi/2-\beta_j$ maximizes $F_{d-1-j}$. Uniqueness gives
\begin{equation}\label{eq:reflected-angles}
 \beta_{d-1-j}=\frac{\pi}{2}-\beta_j,\qquad 0\le j\le d-1 .
\end{equation}
We will use \eqref{eq:ordered-angles} and \eqref{eq:reflected-angles}
in the proof of Theorem~\ref{thm:mad-maximizers}.

It remains to prove \eqref{eq:strict-concavity}. For $1\le j\le d-2$
we use the representation of $F_j$ as the sum of two explicit terms
and a remainder in \eqref{eq:sum-two-terms}. For $j=0$ we use the
product $F_0(\alpha)=\mu(\alpha)q_0(\alpha)$ from
\eqref{eq:first-function}. Reflection then gives the case $j=d-1$.

\pagebreak[3]

\subsection{Strict concavity of \texorpdfstring{$F_j$ for $1\le j\le d-2$}%
{Fj for the interior indices}}\label{subsec:concavity-interior}

The reflection $\alpha\mapsto\pi/2-\alpha$ sends $I_j$ onto
$I_{d-1-j}$, since $\sin^2(\pi/2-\alpha)=1-\sin^2\alpha$.
Differentiating \eqref{eq:threshold-reflection} twice gives
\[
 F_j''(\alpha)=F_{d-1-j}''(\pi/2-\alpha).
\]
Thus it suffices to prove \eqref{eq:strict-concavity} for
$\alpha\le\pi/4$. For the interior indices we may therefore assume
that
\[
 1\le j\le k,\qquad \frac jd\le u=\sin^2\alpha\le\frac{j+1}{d},
 \qquad u\le\frac12 .
\]
We include $u=1/2$ in these estimates. This matters when $d$ is odd,
since in that case $\pi/4$ is an interior point of $I_k$.

By \eqref{eq:sum-two-terms} we have
\[
 F_j(\alpha)=S_j(u)+R_j(u),\qquad S_j(u)=T_j(u)+T_{j+1}(u).
\]
We will show that the second derivative of $S_j(\sin^2\alpha)$ is
negative and that its absolute value exceeds any positive contribution
from the second derivative of $R_j(\sin^2\alpha)$. Put
\[
 v=1-u,\qquad r=\sqrt{uv}=\sin\alpha\cos\alpha,\qquad t=du-j.
\]
Thus $0\le t\le1$. In differentiating with respect to $\alpha$ we
will use
\[
 \frac{\mathrm du}{\mathrm d\alpha}=2r,\qquad
 \frac{\mathrm dv}{\mathrm d\alpha}=-2r,\qquad
 \frac{\mathrm dr}{\mathrm d\alpha}=v-u .
\]

\begin{lemma}\label{lem:sum-curvature}
For $1\le j\le d-2$ and $\alpha\in I_j$, we have
\begin{equation}\label{eq:sum-curvature}
 \frac{\mathrm d^2}{\mathrm d\alpha^2}S_j(\sin^2\alpha)
 =-\frac{2j}{u}T_j(u)
  -\frac{2(d-j-1)}{v}T_{j+1}(u)
  -\frac{t(1-t)}{uv}S_j(u).
\end{equation}
\end{lemma}

\begin{proof}
For $1\le i\le d-1$, the chain rule and \eqref{eq:term-derivative}
give
\[
 \frac{\mathrm d}{\mathrm d\alpha}T_i(\sin^2\alpha)
 =2rT_i'(u)=\frac{i-du}{r}T_i(u).
\]
The derivatives of $i-du$ and $1/r$ with respect to $\alpha$ are
$-2dr$ and $-(v-u)/r^2$, respectively. Applying the product rule
gives
\[
 \frac{\mathrm d^2}{\mathrm d\alpha^2}T_i(\sin^2\alpha)
 =\left(\frac{(i-du)(i-du-v+u)}{uv}-2d\right)T_i(u).
\]
For $i=j$ we have $i-du=-t$, and for $i=j+1$ we have $i-du=1-t$.
In the first case we use $du=j+t$, and in the second we use
$dv=d-j-t$. The two numerators after multiplication by $uv$ are
\begin{align*}
 t(t+v-u)-2duv
   &=t(t+v-u)-2(j+t)v\\
   &=-2jv-t(1-t),\\
 (1-t)(2u-t)-2duv
   &=(1-t)(2u-t)-2(d-j-t)u\\
   &=-2(d-j-1)u-t(1-t).
\end{align*}
Dividing by $uv$, multiplying by $T_j(u)$ and $T_{j+1}(u)$,
respectively, and adding proves \eqref{eq:sum-curvature}.
\end{proof}

All three terms in \eqref{eq:sum-curvature} are nonpositive. The first two will suffice to control the contribution of the
remainder. As in Lemma~\ref{lem:derivative-estimate}, put
$\eta(u)=e(u)-e(v)$. By Lemma~\ref{lem:cap-integral}, we have
$0\le\eta(u)\le1/2$ for $u\le1/2$.

\begin{lemma}\label{lem:remainder-curvature}
Let $1\le j\le k$, $\alpha\in I_j$ and $\alpha\le\pi/4$. Then
\begin{equation}\label{eq:remainder-curvature}
 \frac{\mathrm d^2}{\mathrm d\alpha^2}R_j(\sin^2\alpha)
 <\frac{2T_1(u)}{u}+\frac{2\eta(u)}{v}T_{j+1}(u).
\end{equation}
\end{lemma}

\pagebreak[3]

\begin{proof}
To distinguish angular derivatives from derivatives of $e$, write
\[
 E(\alpha)=e(\sin^2\alpha),\qquad
 \overline E(\alpha)=e(\cos^2\alpha).
\]
By \eqref{eq:cap-combination},
$R_j(u)=E(\alpha)P_j(\alpha)+\overline E(\alpha)(1-P_j(\alpha))$.
Differentiating twice, and suppressing the argument $\alpha$ on the
right, gives
\begin{align*}
 \frac{\mathrm d^2}{\mathrm d\alpha^2}R_j(\sin^2\alpha)
  ={}& E''P_j+\overline E''(1-P_j)\\
     &+2(E'-\overline E')P_j'+\eta(u)P_j'' .
\end{align*}
Since $e'<0$ on $(0,1)$, we have $E'=2r e'(u)<0$ and
$\overline E'=-2r e'(v)>0$. Also $P_j'=S_j(u)/r>0$ by
\eqref{eq:tail-derivative}. Thus the term $2(E'-\overline E')P_j'$
is strictly negative. We estimate the other terms separately.

\medskip
\noindent\textit{The derivatives of $E$ and $\overline E$.}
Put $N=d-2$. By \eqref{eq:cap-second-derivative} and
\eqref{eq:cap-and-first-term}, $4uv\,e''(u)=2T_1(u)/u$. Hence
\[
 E''(\alpha)=4uv\,e''(u)+2(v-u)e'(u)
 =\frac{2T_1(u)}{u}+2(v-u)e'(u)\le\frac{2T_1(u)}{u}.
\]
The equalities here hold throughout $0<\alpha<\pi/2$. Only the
inequality uses $u\le v$. Substituting
$e'(u)=Nq_0(\alpha)-T_1(u)/u$ from \eqref{eq:cap-first-identity}
gives the first identity in \eqref{eq:angular-cap-curvatures}, since
$1-(v-u)=2u$. For the second, replace $\alpha$ by $\pi/2-\alpha$
and use \eqref{eq:reflection} and $T_1(v)=T_{d-1}(u)$. Thus for
every $0<\alpha<\pi/2$ we have
\begin{equation}\label{eq:angular-cap-curvatures}
 \begin{aligned}
 E''(\alpha)&=4T_1(u)+2N(v-u)q_0(\alpha),\\
 \overline E''(\alpha)&=4T_{d-1}(u)-2N(v-u)q_d(\alpha).
 \end{aligned}
\end{equation}
As $u\le v$, \eqref{eq:terms} gives
$T_{d-1}(u)/T_1(u)=(u/v)^{(d-2)/2}\le1$. Therefore
\[
 \overline E''(\alpha)\le4T_{d-1}(u)\le4T_1(u)\le\frac{2T_1(u)}{u}.
\]
The same upper bound holds for the convex combination
$E''P_j+\overline E''(1-P_j)$.

\medskip
\noindent\textit{The second derivative of $P_j$.}
We differentiate $P_j'=S_j(u)/r$. By \eqref{eq:term-derivative},
the derivative of $S_j(\sin^2\alpha)$ is
$(-tT_j(u)+(1-t)T_{j+1}(u))/r$. Consequently,
\[
 P_j''(\alpha)
 =\frac{-(t+v-u)T_j(u)+(2u-t)T_{j+1}(u)}{uv}
 \le\frac{2T_{j+1}(u)}{v}.
\]
Here $t\ge0$ and $v-u\ge0$. Since $\eta(u)\ge0$, we may multiply
this bound by $\eta(u)$. Combining the estimates and omitting the
strictly negative term proves \eqref{eq:remainder-curvature}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:strict-concavity} for $1\le j\le d-2$]
By reflection it suffices to consider $1\le j\le k$ and
$\alpha\in I_j$ with $\alpha\le\pi/4$. Adding
\eqref{eq:sum-curvature} and \eqref{eq:remainder-curvature} gives
\begin{equation}\label{eq:interior-curvature}
 F_j''(\alpha)
 <-\frac{2}{u}\bigl(jT_j(u)-T_1(u)\bigr)
   -\frac{2}{v}\bigl(d-j-1-\eta(u)\bigr)T_{j+1}(u)
   -\frac{t(1-t)}{uv}S_j(u).
\end{equation}
We claim that $T_j(u)\ge T_1(u)$. For $j=1$ this is equality.
For $j\ge2$, \eqref{eq:adjacent-terms} with $i=j$ gives
\[
 \frac{T_{j+1}(u)}{T_{j-1}(u)}
 =\frac{d-j-1}{j-1}\frac{u}{v}
 \ge\frac{(d-j-1)j}{(j-1)(d-j)}>1 ,
\]
where we used $u\ge j/d$ and $d>2j$. By Lemma~\ref{lem:log-concave-sequences},
$T_j(u)^2\ge T_{j-1}(u)T_{j+1}(u)>T_{j-1}(u)^2$.
Log-concavity also gives $T_i(u)/T_{i-1}(u)\ge T_j(u)/T_{j-1}(u)>1$
for $2\le i\le j$. Thus $T_j(u)>T_1(u)$.

The first term on the right of \eqref{eq:interior-curvature} is
therefore nonpositive. The second is strictly negative since
$d-j-1\ge1$ and $\eta(u)\le1/2$. The last is nonpositive since
$0\le t\le1$. This proves \eqref{eq:strict-concavity} for all the
interior indices.
\end{proof}

\pagebreak[3]

\subsection{Strict concavity of \texorpdfstring{$F_0$ and $F_{d-1}$}%
{F0 and Fd-1}}\label{subsec:concavity-ends}

To deduce $F_j''(\alpha)<0$ from \eqref{eq:interior-curvature}
we used $jT_j(u)\ge T_1(u)$. For $j=0$ this fails since $T_0(u)=0$.
We therefore differentiate $F_0(\alpha)=\mu(\alpha)q_0(\alpha)$
from \eqref{eq:first-function} directly. The product rule gives a
negative term $2\mu' q_0'$ since $\mu'>0$ and $q_0'<0$. We will show
that its magnitude exceeds the sum of the other two terms.

\begin{proof}[Proof of \eqref{eq:strict-concavity} for $j=0$ and $j=d-1$]
It suffices by \eqref{eq:threshold-reflection} to consider $j=0$.
Let $0<u=\sin^2\alpha\le1/d$. As before, write $v=1-u$,
$r=\sqrt{uv}$ and $N=d-2$. Put
\[
 q=q_0(\alpha),\qquad p=-q_0'(\alpha)=c_d\cos^N\alpha,\qquad
 z=\tan\alpha=\sqrt{u/v}.
\]
The formula for $p$ follows from \eqref{eq:bottom-volume}. Thus $p>0$
and $T_1(u)=rp$ by \eqref{eq:cap-and-first-term}. Differentiating
$p=c_d\cos^N\alpha$ gives $q_0''(\alpha)=-p'(\alpha)=Nzp$.

\medskip
\noindent\textit{Bounds for the mean and its first two derivatives.}
We claim that
\begin{align}
 \mu(\alpha)&\le 2v,\label{eq:end-mean}\\
 \mu'(\alpha)&\ge 2Nr(1-q)+2vp,\label{eq:end-mean-prime}\\
 \mu''(\alpha)&\le 2Nv(1-q).\label{eq:end-mean-second}
\end{align}
Indeed, by \eqref{eq:mean-bounds}, $\mu(\alpha)\le1+Nu$, and
$2v-(1+Nu)=1-du\ge0$. This proves \eqref{eq:end-mean}.

To prove \eqref{eq:end-mean-prime}, differentiate
$\mu(\alpha)=1+Nu-e(u)+e(v)$ from \eqref{eq:mean-cap}. Using
$e'(v)<0$ and then \eqref{eq:cap-first-identity}, we obtain
\begin{align*}
 \mu'(\alpha)
 &=2r\bigl(N-e'(u)-e'(v)\bigr)\\
 &\ge2r\bigl(N-e'(u)\bigr)
 =2Nr(1-q)+\frac{2rT_1(u)}{u}
 =2Nr(1-q)+2vp .
\end{align*}
In the last step we used $r^2=uv$ and $T_1(u)=rp$.

For \eqref{eq:end-mean-second}, write the same formula for $\mu$ as
$1+Nu-E(\alpha)+\overline E(\alpha)$. Since
$\mathrm d^2u/\mathrm d\alpha^2=2(v-u)$,
\eqref{eq:angular-cap-curvatures} gives
\[
 \mu''(\alpha)
 =2N(v-u)\bigl(1-q-q_d(\alpha)\bigr)
    -4\bigl(T_1(u)-T_{d-1}(u)\bigr).
\]
Here $T_1(u)\ge T_{d-1}(u)$, $0\le v-u\le v$ and
$0\le1-q-q_d(\alpha)\le1-q$. These inequalities prove
\eqref{eq:end-mean-second}.

\medskip
\noindent\textit{An upper bound for $F_0''(\alpha)$.}
The product rule and \eqref{eq:end-mean}--\eqref{eq:end-mean-second}
give
\begin{align*}
 F_0''(\alpha)
 &=\mu''(\alpha)q-2\mu'(\alpha)p+\mu(\alpha)Nzp\\
 &\le2Nv q(1-q)-4Nrp(1-q)-4vp^2+2Nvzp .
\end{align*}
The lower bound for $\mu'$ enters here because its coefficient is
negative. Divide by $2Nv$ and use $r/v=z$. Setting $y=1/2-q$ gives
\begin{align*}
 \frac{F_0''(\alpha)}{2Nv}
 &\le q(1-q)-zp(1-2q)-\frac{2p^2}{N}\\
 &=\frac14-y^2-2zpy-\frac{2p^2}{N}.
\end{align*}
By \eqref{eq:cap-and-first-term} and $q_0(0)=1/2$,
\[
 y=c_d\int_0^{\sqrt u}(1-x^2)^{(d-3)/2}\dd x
 \ge c_d\sqrt u\,v^{(d-3)/2}=zp .
\]
Indeed, the integrand is nonincreasing, so we may bound it from
below by its value at $\sqrt u$. Thus $y^2+2zpy\ge3z^2p^2$, and
\begin{equation}\label{eq:first-curvature}
 \frac{F_0''(\alpha)}{2Nv}
 \le\frac14-\bigl(2+3Nz^2\bigr)\frac{p^2}{N}.
\end{equation}

\pagebreak[3]

\medskip
\noindent\textit{A bound independent of the dimension.}
Put $w=Nz^2$. Since $u\le1/d$,
\[
 0\le w=(d-2)\frac{u}{1-u}\le\frac{d-2}{d-1}<1.
\]
By \eqref{eq:cap-constant-bounds}, $c_d^2\ge N/(2\pi)$. Using
$v=(1+z^2)^{-1}$ and $1+z^2\le\exp(z^2)$, we obtain
\[
 \frac{p^2}{N}=\frac{c_d^2}{N}(1+z^2)^{-N}
 \ge\frac{1}{2\pi}\exp(-w).
\]
The derivative of $(2+3w)\exp(-w)$ is $(1-3w)\exp(-w)$, so its
minimum on $[0,1]$ is attained at one of the endpoints. Both endpoint
values exceed $\pi/2$, since $2>5/\exp(1)>5/3>\pi/2$.
Thus \eqref{eq:first-curvature} gives
\[
 \frac{F_0''(\alpha)}{2Nv}
 \le\frac14-\frac{(2+3w)\exp(-w)}{2\pi}<0 .
\]
This proves \eqref{eq:strict-concavity} for $j=0$.
The identity $F_{d-1}''(\alpha)=F_0''(\pi/2-\alpha)$ proves it for
$j=d-1$ and completes the proof of Theorem~\ref{thm:strict-concavity}.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:mad-maximizers}}{1.1}}
\label{subsec:proof-main}

\begin{proof}
We first determine the maximizing circular cones for $d\ge3$.
By \eqref{eq:envelope} and \eqref{eq:exchange-maxima}, an angle
$\alpha$ maximizes $M_d$ if and only if $F_j(\alpha)=B_j$ for some
index $j$ with $B_j=\max_i B_i$. Theorem~\ref{thm:ordered-maxima}
determines these indices. By Theorem~\ref{thm:strict-concavity}, each
gives exactly one angle $\beta_j$, and the angles are distinct
by \eqref{eq:ordered-angles}.

\medskip
\noindent\textit{Odd dimensions.}
Let $d=2m+1$. The unique largest value among the $B_j$ is $B_m$.
Since $d-1-m=m$, \eqref{eq:reflected-angles} gives
\[
 \beta_m=\frac{\pi}{2}-\beta_m,\qquad\text{hence}\qquad
 \beta_m=\frac{\pi}{4}.
\]
Thus $M_d$ attains its maximum only at $\pi/4$. The corresponding
circular cone is $\Lambda_d$ by \eqref{eq:lorentz-cone}.

\medskip
\noindent\textit{Even dimensions.}
Let $d=2m\ge4$. Now $B_{m-1}=B_m$, and both are strictly larger than
all the other $B_j$. The intervals $I_{m-1}$ and $I_m$ have the
common endpoint $\arcsin\sqrt{m/d}=\pi/4$. Since $\beta_{m-1}$ and
$\beta_m$ lie in the respective interiors, \eqref{eq:reflected-angles} gives
\[
 \beta_{m-1}<\frac{\pi}{4}<\beta_m,\qquad
 \beta_m=\frac{\pi}{2}-\beta_{m-1}.
\]
Setting $\alpha_d=\beta_{m-1}$, we obtain precisely the two maximizing
angles in Theorem~\ref{thm:mad-maximizers}\textup{(b)}.
For $d=2$, Example~\ref{ex:plane} gives the two angles $\pi/8$
and $3\pi/8$, so $\alpha_2=\pi/8$.

\medskip
\noindent\textit{Equality for arbitrary closed convex cones.}
The cones $\{0\}$ and $\R^d$ have mean absolute deviation zero,
whereas a ray has mean absolute deviation $1/2$. Thus neither
$\{0\}$ nor $\R^d$ maximizes $\MAD$. Let $C\subseteq\R^d$ be a
nonempty closed convex cone distinct from these two cones.
By Subsection~\ref{subsec:circular-cones} there is a unique angle
$\alpha\in[0,\pi/2]$ with $\mu(\alpha)=\delta(C)$.
By \eqref{eq:fixed-mad},
\[
 \MAD(C)\le M_d(\alpha)\le\max_{0\le\theta\le\pi/2}M_d(\theta).
\]
Equality in the first inequality holds precisely when $C=QK_\alpha$
for some $Q\in O(d)$. Equality in the second holds precisely at the
angles just determined. This proves \eqref{eq:odd-maximum} and
\eqref{eq:even-maximum}, including all their equality cases.
\end{proof}

For even $d=2m\ge4$, Theorem~\ref{thm:strict-concavity} identifies
$\alpha_d=\beta_{m-1}$ as the unique zero of $F_{m-1}'$ in
$(0,\pi/2)$. Since $\beta_{m-1}\in\operatorname{int}I_{m-1}$, we have
\begin{equation}\label{eq:even-stationarity}
 F_{m-1}'(\alpha_d)=0,\qquad
 \arcsin\sqrt{\frac12-\frac1d}<\alpha_d<\frac{\pi}{4}.
\end{equation}
In Section~\ref{sec:asymptotics} we first use the signs of $F_{m-1}'$
in \eqref{eq:sign-at-peak} to compare $\alpha_d$ with the angle at
which $\mu$ equals $m-1/2$. We then use \eqref{eq:even-stationarity}
to derive the two asymptotic expansions in Theorem~\ref{thm:even-location}.


\section{Statistical dimensions at the maximizing angles and
asymptotic expansions}\label{sec:asymptotics}

\subsection{A bound for the statistical dimension at the maximum of
\texorpdfstring{$F_j$}{Fj}}\label{subsec:mean-at-peak}

Let $d\ge3$. Recall that $q_i(\alpha)=\PP\{V_{\K}=i\}$ and
$\mu(\alpha)=\E V_{\K}$. By Theorem~\ref{thm:strict-concavity},
each of the functions
\[
 F_j(\alpha)=\sum_{i=j+1}^d\bigl(i-\mu(\alpha)\bigr)q_i(\alpha),
 \qquad 0\le\alpha\le\pi/2,
\]
attains its maximum at a unique angle $\beta_j$. What can we say
about the statistical dimension of $K_{\beta_j}$? For even
$d=2m\ge4$, Theorem~\ref{thm:even-location} requires us to show that
$\mu(\beta_{m-1})$ lies strictly between $m-1/2$ and $m$. The
following result compares $\mu(\beta_j)$ with $j+1/2$ and $d/2$
for every index $j$.

\begin{theorem}\label{thm:mean-at-peak}
Let $d\ge3$ and $j\in\{0,\ldots,d-1\}$. Then
\begin{equation}\label{eq:all-peak-means}
\begin{aligned}
 j+\tfrac12 &<\mu(\beta_j)<\tfrac d2
     &&\text{if } j<(d-1)/2,\\
 j+\tfrac12 &=\mu(\beta_j)=\tfrac d2
     &&\text{if } j=(d-1)/2,\\
 \tfrac d2 &<\mu(\beta_j)<j+\tfrac12
     &&\text{if } j>(d-1)/2.
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}[Deduction of \eqref{eq:location-bound} in
Theorem~\ref{thm:even-location}]
For even $d=2m\ge4$ the smaller maximizing angle is
$\alpha_d=\beta_{m-1}$ by Subsection~\ref{subsec:proof-main}.
The first line of \eqref{eq:all-peak-means} gives
\[
 \frac{d-1}{2}=m-\frac12<\mu(\alpha_d)<m=\frac d2 .
\]
For $d=2$, Example~\ref{ex:plane} gives $\mu(\alpha_2)=3/4$.
\end{proof}

\noindent\textit{Reduction to the sign of a derivative.}
By \eqref{eq:reflected-angles} and \eqref{eq:reflection},
\[
 \beta_{d-1-j}=\frac{\pi}{2}-\beta_j,\qquad
 \mu(\beta_{d-1-j})=d-\mu(\beta_j).
\]
If $j>(d-1)/2$, apply the first line of \eqref{eq:all-peak-means}
to $d-1-j$ and subtract the resulting bounds from $d$. This gives
the third line, since $d-(d-1-j+1/2)=j+1/2$. When $d-1-j=j$,
\eqref{eq:reflected-angles} gives $\beta_j=\pi/4$ and hence
$\mu(\beta_j)=d/2$.

Suppose that $j<(d-1)/2$. Since $j$ is an integer, $j+1\le d/2$.
Hence $\sin^2\beta_j<(j+1)/d\le1/2$ by \eqref{eq:maximizing-interval}.
As $\mu$ is strictly increasing, $\mu(\beta_j)<\mu(\pi/4)=d/2$.
For $j=0$ we also have $\mu(\beta_0)>\mu(0)=1/2$ because $\beta_0>0$.

It remains to prove the lower bound for $1\le j<(d-1)/2$.
To see why the location of $\beta_j$ in Theorem~\ref{thm:localization}
alone does not suffice, combine \eqref{eq:mean-bounds} with
$\sin^2\beta_j>j/d$. This gives only
\[
 \mu(\beta_j)\ge\frac12+(d-1)\sin^2\beta_j
    >\frac12+(d-1)\frac jd=j+\frac12-\frac jd .
\]
We can use the derivative of $F_j$ to decide on which side of
$j+1/2$ the mean lies. Since $\mu(0)=1/2<j+1/2<d/2=\mu(\pi/4)$,
the continuity and strict increase of $\mu$ give a unique angle
$\gamma_j\in(0,\pi/4)$ such that
\begin{equation}\label{eq:half-integer-angle}
 \mu(\gamma_j)=j+\frac12.
\end{equation}
We want to show that $\gamma_j<\beta_j$. By \eqref{eq:sign-at-peak},
$F_j'$ is positive before $\beta_j$, vanishes at $\beta_j$ and is
negative after $\beta_j$ in $(0,\pi/2)$. Thus it suffices to prove
\begin{equation}\label{eq:half-integer-sign}
 F_j'(\gamma_j)>0,\qquad 1\le j<(d-1)/2 .
\end{equation}
We will express this derivative as a sum of two terms. The first is
twice a covariance that we will show is nonnegative. The second is
a positive multiple of $q_j(\gamma_j)-q_{j+1}(\gamma_j)$. Thus it
will remain to compare the probabilities at the two integers on
either side of the mean.

\pagebreak

\subsection{The derivative of \texorpdfstring{$F_j$}{Fj} when the statistical
dimension is a half-integer}\label{subsec:half-integer-derivative}

Throughout this subsection let $1\le j<(d-1)/2$. For a given angle
$\alpha$ write $V=V_{\K}$ and $q_i=q_i(\alpha)$. Recall from
\eqref{eq:gamma-ratio} and \eqref{eq:b-coefficients} that
\[
 h(x)=\frac{\Gamma((x+1)/2)}{\Gamma(x/2)},\qquad
 b_i=2h(i)h(d-i)\quad(1\le i\le d-1),\qquad b_0=b_d=0 .
\]
By Lemma~\ref{lem:log-concave-sequences}, $b_i=b_{d-i}$ and
$b_0<b_1<\cdots<b_{\lfloor d/2\rfloor}$.

\begin{lemma}\label{lem:covariance-identity}
Define $f_j$ on $\{0,\ldots,d\}$ by
\begin{equation}\label{eq:half-integer-function}
 f_j(i)=
 \begin{cases}
 0,   & i<j,\\
 1/4, & i=j,\\
 3/4, & i=j+1,\\
 1,   & i>j+1 .
 \end{cases}
\end{equation}
At $\alpha=\gamma_j$ we have
\begin{equation}\label{eq:half-integer-derivative}
 F_j'(\alpha)
   =2\operatorname{Cov}\bigl(b_V,f_j(V)\bigr)
     +\frac{\mu'(\alpha)}4\bigl(q_j-q_{j+1}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We first differentiate at an arbitrary $\alpha\in(0,\pi/2)$.
Write $C_i=b_iq_i$ for $0\le i\le d$, and put $C_{-1}=C_{d+1}=0$.
By \eqref{eq:tail-derivative} and \eqref{eq:term-mass-relation},
the derivative of $P_i(\alpha)=\PP\{V>i\}$ is $C_i+C_{i+1}$ for
$0\le i\le d-1$. This also holds for $P_{-1}=1$ and $P_d=0$
since $C_0=C_d=0$. Now
\[
 q_i=P_{i-1}(\alpha)-P_i(\alpha),\qquad
 \mu(\alpha)=\sum_{i=0}^{d-1}P_i(\alpha).
\]
Each mass $q_i$ occurs in exactly $i$ summands of the last sum.
Differentiating gives
\begin{equation}\label{eq:probability-and-mean-derivatives}
 q_i'(\alpha)=C_{i-1}-C_{i+1},\qquad
 \mu'(\alpha)=2\sum_{i=0}^d C_i=2\E b_V>0 .
\end{equation}
Here each $C_i$ with $1\le i\le d-1$ occurs twice in the sum of
the derivatives of the tails.

Next differentiate \eqref{eq:threshold-sum} and move the term
arising from the derivative of $\mu$ to the left. Writing
$\mu=\mu(\alpha)$, we get
\begin{align*}
 F_j'(\alpha)+\mu'(\alpha)P_j(\alpha)
 &=\sum_{i=j+1}^d(i-\mu)(C_{i-1}-C_{i+1})\\
 &=\sum_{\ell=j}^{d-1}(\ell+1-\mu)C_\ell
     -\sum_{\ell=j+2}^{d+1}(\ell-1-\mu)C_\ell\\
 &=(j+1-\mu)C_j+(j+2-\mu)C_{j+1}
        +2\sum_{\ell=j+2}^{d}C_\ell .
\end{align*}
In the last step the coefficients of $C_\ell$ in the two sums
differ by $2$ for $j+2\le\ell\le d-1$, and $C_d=C_{d+1}=0$.

Now set $\alpha=\gamma_j$. By \eqref{eq:half-integer-angle}
the coefficients of $C_j$ and $C_{j+1}$ become $1/2$ and $3/2$.
Thus the last line equals $2\E[b_V f_j(V)]$. Moreover,
\eqref{eq:half-integer-function} differs from the indicator of
$\{i>j\}$ only at $j$ and $j+1$, so
\[
 \E f_j(V)-P_j(\alpha)=\frac14(q_j-q_{j+1}).
\]
Subtracting $\mu'(\alpha)P_j(\alpha)$ and using
$\mu'(\alpha)=2\E b_V$ gives
\[
 F_j'(\alpha)=2\bigl(\E[b_V f_j(V)]-\E b_V\,\E f_j(V)\bigr)
       +\mu'(\alpha)\bigl(\E f_j(V)-P_j(\alpha)\bigr).
\]
This proves \eqref{eq:half-integer-derivative}.
\end{proof}

\pagebreak

We now determine the sign of the covariance in
\eqref{eq:half-integer-derivative}. For this step it suffices to know that
$\gamma_j$ is in $(0,\pi/4)$.

\begin{lemma}\label{lem:paired-covariance}
For $0<\alpha<\pi/4$ we have
$\operatorname{Cov}\bigl(b_V,f_j(V)\bigr)\ge0$.
\end{lemma}

\begin{proof}
The function $f_j$ is nondecreasing, but $b_i$ decreases in the
second half of the index range. We use $b_i=b_{d-i}$ to group the
indices $i$ and $d-i$ together.
Put
\[
 I=\min\{V,d-V\},\qquad
 g(i)=\E[f_j(V)\mid I=i],\qquad 0\le i\le\lfloor d/2\rfloor .
\]
To show that $g$ is nondecreasing, consider for $0\le i\le j$ the
conditional probabilities
\[
 p_i=\PP\{V=d-i\mid I=i\}=\frac{q_{d-i}}{q_i+q_{d-i}}.
\]
We claim that
\begin{equation}\label{eq:paired-probabilities}
 p_0<p_1<\cdots<p_j<1/2.
\end{equation}
For $1\le i\le j$, formula \eqref{eq:interior-volumes} gives
\[
 \frac{p_i}{1-p_i}=\frac{q_{d-i}}{q_i}=(\tan\alpha)^{d-2i}.
\]
These ratios increase with $i$ and are less than one since
$0<\tan\alpha<1$ and $d-2j>0$.

For $i=0$ we use the integrals in \eqref{eq:top-volume} and
\eqref{eq:bottom-volume}. Put $u=\sin^2\alpha$, $v=\cos^2\alpha$ and
\[
 A_d(s)=\int_0^1\frac{x^{d-2}}{\sqrt{1-sx^2}}\dd x,\qquad 0<s<1.
\]
The substitution $\sin\beta=\sqrt u\,x$ gives
$q_d=c_d u^{(d-1)/2}A_d(u)$. Replacing $\alpha$ by $\pi/2-\alpha$
gives $q_0=c_d v^{(d-1)/2}A_d(v)$. Since $u<v$ and the integrand
increases strictly with $s$ for $x>0$,
\[
 \frac{p_0}{1-p_0}=(\tan\alpha)^{d-1}\frac{A_d(u)}{A_d(v)}
 <(\tan\alpha)^{d-2}=\frac{p_1}{1-p_1}.
\]
This proves \eqref{eq:paired-probabilities}.

For $i\le j$ the larger index $d-i$ is at least $j+2$.
By \eqref{eq:half-integer-function} we therefore have
\[
 g(i)=p_i\quad(i<j),\qquad
 g(j)=\tfrac14(1-p_j)+p_j,\qquad
 p_j<g(j)<\tfrac58 .
\]
If $I=j+1$, then $V\ge j+1$, so $g(j+1)\ge3/4$. This includes
$j+1=d/2$, when the only possible value is $V=d/2$. For $i\ge j+2$ we have $g(i)=1$.
Thus $g$ is nondecreasing on the entire range of $I$.

Since $b_V=b_I$, conditioning on $I$ gives
$\operatorname{Cov}(b_V,f_j(V))=\operatorname{Cov}(b_I,g(I))$.
If $I'$ is an independent copy of $I$, then
\[
 2\operatorname{Cov}(b_I,g(I))
 =\E\bigl[(b_I-b_{I'})(g(I)-g(I'))\bigr]\ge0,
\]
because $i\mapsto b_i$ and $g$ are both nondecreasing on that range.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mean-at-peak}]
To prove \eqref{eq:half-integer-sign}, set $\alpha=\gamma_j$ and
$u=\sin^2\alpha$. By \eqref{eq:half-integer-derivative},
\eqref{eq:probability-and-mean-derivatives} and
Lemma~\ref{lem:paired-covariance}, it suffices to show that
$q_j>q_{j+1}$. By \eqref{eq:mean-bounds} and \eqref{eq:half-integer-angle},
\[
 \frac12+(d-1)u\le\mu(\alpha)=j+\frac12,\qquad
 u\le\frac{j}{d-1},\qquad \frac{u}{1-u}\le\frac{j}{d-j-1}.
\]
Since $d-j-1>j$, we can use the strict decrease of
$h(x+1)/\sqrt{x}$ from Lemma~\ref{lem:gamma-ratio} at $x=j$
and $x=d-j-1$. Together with \eqref{eq:interior-volumes}, this gives
\[
 \frac{q_{j+1}}{q_j}
 =\frac{h(d-j)}{h(j+1)}\sqrt{\frac{u}{1-u}}
 <\sqrt{\frac{d-j-1}{j}\frac{u}{1-u}}\le1.
\]
Thus $F_j'(\gamma_j)>0$, which gives $\gamma_j<\beta_j$ by
\eqref{eq:sign-at-peak}. Hence $\mu(\beta_j)>\mu(\gamma_j)=j+1/2$,
as required.
\end{proof}

\pagebreak

\subsection{An equation for the maximizing angle in even dimensions}
\label{subsec:even-equation}

We now turn to the expansions \eqref{eq:angle-asymptotic} and
\eqref{eq:mean-asymptotic} in Theorem~\ref{thm:even-location}.
For the rest of the section, let $d=2m\ge4$ and let
$\alpha_d=\beta_{m-1}$ be the smaller maximizing angle. Put
\begin{equation}\label{eq:even-variables}
 u_d=\sin^2\alpha_d,\qquad v_d=1-u_d,\qquad
 t_d=\cos(2\alpha_d)=1-2u_d.
\end{equation}
By \eqref{eq:even-stationarity},
\begin{equation}\label{eq:even-range}
 \frac12-\frac1d<u_d<\frac12,\qquad 0<t_d<\frac2d.
\end{equation}
An expansion of $t_d$ will give both quantities of interest.
Indeed, $\pi/2-2\alpha_d=\arcsin t_d$, and the formula for the
mean in \eqref{eq:mean-cap} gives
\begin{equation}\label{eq:recover-angle-mean}
 \alpha_d=\frac{\pi}{4}-\frac12\arcsin t_d,\qquad
 \mu(\alpha_d)=m-(m-1)t_d-e(u_d)+e(v_d).
\end{equation}

Our starting point is the equation $F_{m-1}'(\alpha_d)=0$.
In \eqref{eq:threshold-derivative} the two terms
$T_{m-1}(u_d)$ and $T_m(u_d)$ occur together with contributions
from the two spherical caps. We first show that the latter remain
exponentially small even after division by
$S_{m-1}(u_d)=T_{m-1}(u_d)+T_m(u_d)$. The interval in
\eqref{eq:even-range} serves two purposes. It keeps $u_d$ and $v_d$
away from zero, and it keeps $4u_dv_d$ so close to one that even
its power $(4u_dv_d)^{d/4}$ stays bounded away from zero.

\begin{lemma}\label{lem:central-estimates}
There are constants $c>0$ and $C>0$, independent of $d$, such that
for $1/2-1/d\le u\le1/2$ and $v=1-u$,
\begin{align}
 e(u)+e(v)+|e'(u)|+|e'(v)|&\le C\exp(-cd),
     \label{eq:small-caps}\\
 S_{m-1}(u)\ge T_m(u)&\ge\frac{3}{16}.
     \label{eq:central-term-lower}
\end{align}
\end{lemma}

\begin{proof}
Both $u$ and $v$ belong to $[1/4,3/4]$. For $s=u$ or $s=v$,
recall from \eqref{eq:cap-integral} and \eqref{eq:cap-derivative} that
\begin{align*}
 e(s)&=c_d\int_{\sqrt s}^1\left(1-\frac{s}{x^2}\right)
                 (1-x^2)^{(d-3)/2}\dd x,\\
 -e'(s)&=c_d\int_{\sqrt s}^1\frac{1}{x^2}
                 (1-x^2)^{(d-3)/2}\dd x .
\end{align*}
For $\sqrt s\le x\le1$ we have $0\le1-s/x^2\le1$,
$x^{-2}\le4$ and $1-x^2\le3/4$. It follows that
\[
 e(s)+|e'(s)|\le 5c_d(3/4)^{(d-3)/2}.
\]
By \eqref{eq:cap-constant-bounds}, $c_d\le\sqrt{(d-1)/(2\pi)}$.
This proves \eqref{eq:small-caps}, for instance with
$c=\tfrac14\log(4/3)$, since $\sqrt d\,(3/4)^{d/4}$ is bounded.

For the second bound we use the beta integral. Since $m\ge2$,
\[
 \frac{\Gamma(m/2)^2}{\Gamma(m)}
 =\int_0^1[x(1-x)]^{m/2-1}\dd x
 \le 4^{1-m/2}.
\]
Also $4uv=1-(1-2u)^2\ge1-4/d^2$. By \eqref{eq:terms} and
Bernoulli's inequality with exponent $m/2=d/4\ge1$, we obtain
\[
 T_m(u)=\frac{\Gamma(m)}{\Gamma(m/2)^2}(uv)^{m/2}
 \ge\frac14(4uv)^{m/2}
 \ge\frac14\left(1-\frac4{d^2}\right)^{d/4}
 \ge\frac14\left(1-\frac1d\right).
\]
Since $d\ge4$ and $S_{m-1}(u)\ge T_m(u)$, this proves
\eqref{eq:central-term-lower}.
\end{proof}

We can now express $d t_d$, up to an exponentially small error,
in terms of the ratio $T_m(u_d)/T_{m-1}(u_d)$. Recall from
\eqref{eq:terms} that for $d=2m$,
\[
 T_i(u)=\frac{\Gamma(m)}{\Gamma(i/2)\Gamma(m-i/2)}
           u^{i/2}(1-u)^{m-i/2},\qquad 1\le i\le 2m-1 .
\]

\pagebreak

\begin{proposition}\label{prop:angle-equation}
As $d=2m\to\infty$, with $c$ as in Lemma~\ref{lem:central-estimates},
\begin{equation}\label{eq:angle-equation}
 d t_d=
 \frac{2}{\displaystyle 1+\frac{h(m)}{h(m-1)}
                        \sqrt{\frac{1-t_d}{1+t_d}}}
 +O\bigl(\exp(-cd)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
For brevity put $u=u_d$, $v=v_d$, $S=S_{m-1}(u)$ and
$P=P_{m-1}(\alpha_d)$. We have $du=m(1-t_d)$, so
$(m-1)-du=mt_d-1$. Substituting $j=m-1$ and $\alpha=\alpha_d$
in \eqref{eq:threshold-derivative} and dividing by $S$ gives
\[
 0=mt_d-1+\frac{T_m(u)}{S}+e(u)-e(v)
       +\frac{2uv}{S}\bigl(e'(u)P-e'(v)(1-P)\bigr).
\]
Since $0\le P\le1$ and $2uv\le1/2$, the two bounds in
Lemma~\ref{lem:central-estimates} show that all terms involving $e$
or $e'$ are $O(\exp(-cd))$. Using $1-T_m(u)/S=T_{m-1}(u)/S$ and
multiplying by two, we obtain
\begin{equation}\label{eq:two-central-terms}
 d t_d=\frac{2T_{m-1}(u)}{T_{m-1}(u)+T_m(u)}+O\bigl(\exp(-cd)\bigr).
\end{equation}
From \eqref{eq:terms}, \eqref{eq:gamma-ratio} and
\eqref{eq:even-variables} we have
\[
 \frac{T_m(u)}{T_{m-1}(u)}
 =\frac{\Gamma((m-1)/2)\Gamma((m+1)/2)}{\Gamma(m/2)^2}
     \sqrt{\frac{u}{v}}
 =\frac{h(m)}{h(m-1)}\sqrt{\frac{1-t_d}{1+t_d}} .
\]
Substitution in \eqref{eq:two-central-terms} proves
\eqref{eq:angle-equation}.
\end{proof}

\subsection{Proof of the asymptotic expansions in
Theorem~\texorpdfstring{\ref{thm:even-location}}{1.5}}
\label{subsec:asymptotic-proof}

The product in the denominator of \eqref{eq:angle-equation} has two
factors close to one. We take logarithms so that we can see how the
first-order terms of the two factors cancel. For the factor involving
$h$, the recurrence \eqref{eq:gamma-ratio-product} suffices.

\begin{lemma}\label{lem:central-gamma-quotient}
As $m\to\infty$ with $d=2m$,
\begin{equation}\label{eq:central-gamma-quotient}
 L_m:=\log\frac{h(m)}{h(m-1)}
 =\frac{1}{2(m-1)}+O(m^{-3})
 =\frac1d+\frac{2}{d^2}+O(d^{-3}).
\end{equation}
\end{lemma}

\begin{proof}
First, $L_m\to0$. Indeed, $h(m-1)h(m)=(m-1)/2$ by
\eqref{eq:gamma-ratio-product}, and Lemma~\ref{lem:gamma-ratio}
gives $h(x)^2\le x/2$. Consequently,
\[
 1\le\frac{m-1}{2h(m-1)^2}
   =\frac{h(m)}{h(m-1)}
   =\frac{2h(m)^2}{m-1}\le\frac{m}{m-1}.
\]
To estimate $L_m$, we compare it with $L_{m+2}$. The step of two
allows us to eliminate the Gamma functions, since
\[
 \frac{h(x+2)}{h(x)}
 =\frac{h(x+1)h(x+2)}{h(x)h(x+1)}=\frac{x+1}{x}.
\]
Applying this identity at $x=m$ and $x=m-1$ yields
\begin{align*}
 L_m-L_{m+2}
 &=\log\left(\frac{m}{m+1}\cdot\frac{m}{m-1}\right)
   =\log\left(1+\frac{1}{m^2-1}\right)\\
 &=\frac{1}{m^2-1}+O(m^{-4})
   =\frac{1}{2(m-1)}-\frac{1}{2(m+1)}+O(m^{-4}).
\end{align*}
Summing with $m$ replaced by $m,m+2,m+4,\ldots$, the left side
telescopes to $L_m$ and the two fractions telescope to $1/(2(m-1))$.
The sum of the errors is $O(m^{-3})$ since
\[
 \sum_{r=0}^\infty(m+2r)^{-4}
 \le m^{-4}+\int_0^\infty(m+2x)^{-4}\dd x
 =m^{-4}+\frac{1}{6m^3}.
\]
Finally $1/(2(m-1))=1/(d-2)=1/d+2/d^2+O(d^{-3})$.
\end{proof}

\pagebreak

\begin{proof}[Proof of \eqref{eq:angle-asymptotic} and
\eqref{eq:mean-asymptotic} in Theorem~\ref{thm:even-location}]
Put
\[
 x_d=L_m+\frac12\log\frac{1-t_d}{1+t_d},\qquad
 G(x)=\frac{2}{1+\exp(x)}.
\]
Then \eqref{eq:angle-equation} reads
\begin{equation}\label{eq:angle-log-form}
 d t_d=G(x_d)+O\bigl(\exp(-cd)\bigr).
\end{equation}

\medskip
\noindent\textit{The cancellation of the terms of order $1/d$.}
By \eqref{eq:even-range} we have $t_d=O(d^{-1})$. Taylor expansion
at zero gives $\tfrac12\log((1-t)/(1+t))=-t+O(t^3)$. Therefore,
by \eqref{eq:central-gamma-quotient},
\begin{equation}\label{eq:log-terms}
 x_d=\frac1d+\frac{2}{d^2}-t_d+O(d^{-3}).
\end{equation}
In particular, $x_d=O(d^{-1})$. Since $G$ is smooth and $G(0)=1$,
we have $G(x)=1+O(x)$ as $x\to0$. Substituting in
\eqref{eq:angle-log-form} gives
\[
 d t_d=1+O(d^{-1}),\qquad t_d=\frac1d+O(d^{-2}).
\]
The term $1/d$ from $L_m$ in \eqref{eq:log-terms} therefore cancels
the leading term of $-t_d$. It follows that $x_d=O(d^{-2})$.
Using $G(x)=1+O(x)$ once more in \eqref{eq:angle-log-form}, we get
\[
 d t_d=1+O(d^{-2}),\qquad t_d=\frac1d+O(d^{-3}).
\]
This explains why the expansion of $t_d$ has no term of order
$d^{-2}$.

To find the next coefficient, substitute $t_d=1/d+O(d^{-3})$
back into \eqref{eq:log-terms}. We obtain $x_d=2/d^2+O(d^{-3})$.
Since $G'(0)=-1/2$, equation \eqref{eq:angle-log-form} now gives
\[
 d t_d=1-\frac{x_d}{2}+O(x_d^2)+O\bigl(\exp(-cd)\bigr)
      =1-\frac1{d^2}+O(d^{-3}).
\]
Consequently,
\begin{equation}\label{eq:cosine-expansion}
 t_d=\frac1d-\frac1{d^3}+O(d^{-4}).
\end{equation}

\medskip
\noindent\textit{The half-opening angle.}
By \eqref{eq:cosine-expansion}, $t_d^3=d^{-3}+O(d^{-5})$.
Using \eqref{eq:recover-angle-mean} and the Taylor expansion of
$\arcsin t$ at zero, we get
\begin{align*}
 \alpha_d
 &=\frac{\pi}{4}-\frac12\left(t_d+\frac{t_d^3}{6}+O(t_d^5)\right)\\
 &=\frac{\pi}{4}-\frac1{2d}+\frac1{2d^3}-\frac1{12d^3}
                     +O(d^{-4})\\
 &=\frac{\pi}{4}-\frac1{2d}+\frac5{12d^3}+O(d^{-4}).
\end{align*}
This proves \eqref{eq:angle-asymptotic}.

\medskip
\noindent\textit{The statistical dimension.}
By \eqref{eq:recover-angle-mean}, \eqref{eq:small-caps} and
\eqref{eq:cosine-expansion},
\begin{align*}
 \mu(\alpha_d)
 &=\frac d2-\left(\frac d2-1\right)t_d+O\bigl(\exp(-cd)\bigr)\\
 &=\frac d2-\left(\frac d2-1\right)
       \left(\frac1d-\frac1{d^3}+O(d^{-4})\right)+O\bigl(\exp(-cd)\bigr)\\
 &=\frac{d-1}{2}+\frac1d+\frac1{2d^2}+O(d^{-3}).
\end{align*}
This proves \eqref{eq:mean-asymptotic} and completes the proof of
Theorem~\ref{thm:even-location}.
\end{proof}

By reflection, the two maximizing angles differ by $\arcsin t_d$,
which tends to zero by \eqref{eq:cosine-expansion}. Their statistical
dimensions differ by $d-2\mu(\alpha_d)$, which tends to one by
\eqref{eq:mean-asymptotic}.


\subsection*{Acknowledgements}
This work was funded by the Deutsche Forschungsgemeinschaft
(DFG, German Research Foundation) under Germany's Excellence
Strategy -- EXC 2044/2 -- 390685587, Mathematics M\"unster:
\emph{Dynamics--Geometry--Structure}.
It was also supported by the Research Training Group
\emph{Rigorous Analysis of Complex Random Systems}, funded by
the Deutsche Forschungsgemeinschaft  -- GRK 3027 -- Project number 524444762.


\begin{thebibliography}{9}

\bibitem{Amelunxen11}
D.~Amelunxen,
\href{https://digital.ub.uni-paderborn.de/download/pdf/34332.pdf}%
{\emph{Geometric analysis of the condition of the convex
feasibility problem}},
Ph.D. thesis, University of Paderborn, 2011.

\bibitem{Amelunxen18}
D.~Amelunxen,
\href{https://damelunx.github.io/conivol/articles/conic-intrinsic-volumes.html}%
{\emph{Conic intrinsic volumes and the (bivariate)
chi-bar-squared distribution}},
vignette for the R package \emph{conivol}, 12 April 2018.

\bibitem{AmelunxenLotz}
D.~Amelunxen and M.~Lotz,
\href{https://doi.org/10.1007/s00454-017-9904-9}%
{\emph{Intrinsic volumes of polyhedral cones:
A combinatorial perspective}},
Discrete Comput. Geom. \textbf{58} (2017), no.~2, 371--409.

\bibitem{ALMT}
D.~Amelunxen, M.~Lotz, M.~B.~McCoy and J.~A.~Tropp,
\href{https://doi.org/10.1093/imaiai/iau005}%
{\emph{Living on the edge: Phase transitions in convex
programs with random data}},
Inform. Inference \textbf{3} (2014), no.~3, 224--294.

\bibitem{Kabluchko}
Z.~Kabluchko,
\emph{Extremal properties of circular cones},
preprint, 2026,
\href{https://arxiv.org/abs/2612.27645}{arXiv:2612.27645}.

\bibitem{Lotz}
M.~Lotz,
\href{https://doi.org/10.4171/OWR/2015/38}%
{\emph{Integral geometry and phase transitions in conic
optimization}},
in \emph{Applied Harmonic Analysis and Sparse Approximation},
Oberwolfach Rep. \textbf{12} (2015), report no.~38, 2220--2223.

\bibitem{McCoyTropp}
M.~B.~McCoy and J.~A.~Tropp,
\href{https://doi.org/10.1007/s00454-014-9595-4}%
{\emph{From Steiner formulas for cones to concentration
of intrinsic volumes}},
Discrete Comput. Geom. \textbf{51} (2014), no.~4, 926--963.

\bibitem{Schneider}
R.~Schneider,
\href{https://doi.org/10.1007/978-3-031-15127-9}%
{\emph{Convex Cones: Geometry and Probability}},
Lecture Notes in Mathematics, vol.~2319,
Springer, Cham, 2022.

\end{thebibliography}
\end{document}